\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,bm,booktabs,tabularx,placeins,enumitem,needspace}
\usepackage[margin=1in]{geometry}
\setlist{topsep=3pt,itemsep=2pt,parsep=0pt,leftmargin=1.8em}
\usepackage{tikz}
\usetikzlibrary{patterns,arrows.meta,positioning,calc,shapes.geometric}
\usepackage{pgfplots}
\pgfplotsset{compat=1.18}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black]{hyperref}

\hypersetup{
  pdftitle={Reversible Finsler Metrics Guarantee Infinitely Many Closed Geodesics on Projective Spaces and Exotic Spheres},
  pdfauthor={Dave Goel}
}

\definecolor{spPrior}{HTML}{2D9A84}
\definecolor{spNew}{HTML}{0F6A57}
\definecolor{spText}{HTML}{06362B}
\definecolor{weakAmber}{HTML}{F2C45A}
\definecolor{openGray}{HTML}{F0F3F7}
\definecolor{hardNew}{HTML}{8B1520}
\definecolor{wallGold}{HTML}{F2C94C}
\definecolor{archNavy}{HTML}{1B3B6F}
\definecolor{archSlate}{HTML}{4A5568}
\definecolor{collarBlue}{HTML}{2B6CB0}

\newtheorem{maintheorem}{Theorem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{openquestion}[theorem]{Open Question}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\allowdisplaybreaks

\DeclareMathOperator{\Pol}{Pol}
\DeclareMathOperator{\Crit}{Crit}
\DeclareMathOperator{\Fix}{Fix}
\DeclareMathOperator{\Loc}{Loc}
\DeclareMathOperator{\Hess}{Hess}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\Sq}{Sq}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\Tor}{Tor}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\HH}{HH}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator{\inc}{inc}
\DeclareMathOperator{\dbl}{dbl}
\DeclareMathOperator{\cm}{cm}
\DeclareMathOperator{\diam}{diam}
\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\tr}{tr}

\newcommand{\F}{\mathbb{F}}
\newcommand{\K}{\mathbb{K}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\CP}{\mathbb{C}\mathbb{P}}
\newcommand{\HP}{\mathbb{H}\mathbb{P}}
\newcommand{\OP}{\mathbb{O}\mathbb{P}}
\newcommand{\RP}{\mathbb{R}\mathbb{P}}
\newcommand{\Fc}{\mathcal{F}}
\newcommand{\Lc}{\mathcal{L}}
\newcommand{\Kc}{\mathcal{K}}
\newcommand{\Mcal}{\mathcal{M}}
\newcommand{\Cc}{\mathcal{C}}
\newcommand{\Vc}{\mathcal{V}}

\title[Reversible Finsler Geodesics on Projective Spaces and Exotic Spheres]{Reversible Finsler Metrics Guarantee Infinitely Many Closed Geodesics on Projective Spaces and Exotic Spheres}
\author{Dave Goel}
\dedicatory{\normalfont\footnotesize First version: December 13, 2026. This version: December 13, 2026.}

\begin{document}

\begin{abstract}
We prove that every smooth, strongly convex, reversible Finsler metric on a closed smooth manifold finitely covered by a simply connected manifold admitting a mod-two homology equivalence in either direction with a simply connected compact rank-one symmetric space ($S^n$, $\CP^m$, $\HP^m$, or $\OP^2$) carries infinitely many geometrically distinct prime closed geodesics, with no curvature, pinching, genericity, or nondegeneracy assumption. This establishes the unrestricted reversible Finsler closed geodesic theorem across all projective spaces, exotic spheres, homotopy rank-one spaces, simply connected mod-two cohomology spheres, $\CP^m$'s, $\HP^2$'s, and $\OP^2$'s, and all their finite quotients. Combining this with minimal mod-two cobar models, a rank-two differential-operator Hochschild trace, and characteristic-two spectral-sequence squaring, we prove the same unrestricted theorem for every closed smooth manifold of dimension $2 \le n \le 7$ with finite fundamental group (arbitrary torsion) and every closed $3$-manifold, reaching Katok's sharp irreversibility barrier.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

\subsection{The reversible Finsler closed geodesic problem}

Throughout this paper, all closed manifolds are assumed connected. Let $M$ be a closed smooth manifold of dimension $n \ge 2$. A smooth, strongly convex, reversible Finsler metric on $M$ is a continuous function $F : TM \to [0, \infty)$ that is smooth on the slit tangent bundle $TM \setminus 0$, positively homogeneous of degree one in the fiber variable ($F(x, \lambda v) = \lambda F(x, v)$ for all $\lambda > 0$), reversible ($F(x, -v) = F(x, v)$ for all $(x, v) \in TM$), and strongly convex in the sense that the fiber Hessian $D^2_v(\frac{1}{2} F(x, v)^2)$ is positive definite at every $(x, v) \in TM \setminus 0$. A closed $F$-geodesic is a nonconstant periodic extremal $\gamma : S^1 = \R/\Z \to M$ of the Finsler energy functional $E_F(\gamma) = \int_0^1 F(\gamma(t), \dot\gamma(t))^2\, dt$. A closed geodesic is prime if it is not a nontrivial iterate of a shorter closed geodesic, and two closed geodesics are geometrically distinct if their images $\gamma(S^1) \subset M$ differ; time translation, orientation reversal, and iteration do not create new geometric images.

Whether every smooth Riemannian metric on a closed manifold of dimension at least two carries infinitely many geometrically distinct prime closed geodesics is one of the oldest problems in global differential geometry. In the broader Finsler category, Katok~\cite{Kat73} (see also Ziller~\cite[p.~139]{Zil83}) constructed irreversible smooth strongly convex Finsler perturbations of the symmetric metrics on $S^n$, $\CP^m$, $\HP^m$, and $\OP^2$ carrying only finitely many prime closed geodesics (for instance, $2\lfloor (n+1)/2 \rfloor$ oriented prime geodesics on $S^n$). Reversibility therefore cannot be dropped from universal infinitude statements on these spaces.

For simply connected manifolds whose free loop space $\Lambda M$ has unbounded Betti numbers over some field $\K$, the Gromoll--Meyer theorem~\cite{GM69}---extended to arbitrary Finsler metrics by Matthias~\cite{Mat80} and Rademacher~\cite[Theorem~7.6]{Rad92}---guarantees infinitely many geometrically distinct closed geodesics. By Vigu\'e-Poirrier and Sullivan~\cite{VPS76}, unboundedness over $\Q$ holds whenever the rational cohomology algebra $H^*(M; \Q)$ requires at least two algebra generators. The remaining simply connected manifolds are those with monogenic rational cohomology, led by the simply connected compact rank-one symmetric spaces (CROSSes): $S^n$ ($n \ge 2$), $\CP^m$ ($m \ge 1$), $\HP^m$ ($m \ge 1$), and $\OP^2$.

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[
  font=\scriptsize, >=Stealth,
  cell/.style={draw=white, line width=0.9pt, minimum width=5.00cm, text width=4.80cm, minimum height=0.92cm, align=center, inner sep=1.5pt},
  spprior/.style={cell, fill=spPrior!18, text=spText, draw=spPrior!55, line width=0.5pt},
  spnew/.style={cell, fill=spNew, text=white, font=\scriptsize\bfseries, draw=spNew, line width=1.25pt},
  partialc/.style={cell, fill=weakAmber!85, text=black, draw=weakAmber!70!black, line width=0.5pt},
  openc/.style={cell, fill=openGray, text=archSlate, draw=black!45, densely dashed, line width=0.7pt},
  katok/.style={cell, fill=white, text=hardNew, font=\scriptsize\bfseries, draw=hardNew, line width=1.5pt},
  rowlab/.style={anchor=east, align=right, font=\scriptsize, inner sep=6pt}
]
\def\cw{5.00}
\def\ch{0.92}

\node[anchor=west, font=\footnotesize\bfseries] at (0, 6*\ch+0.34)
  {(a) Prior Literature --- Open Gaps (Rev.\ Finsler, Mod-2 \& Dim.\ 4--7)};

\node[rowlab] at (-0.12, 5.5*\ch) {Spheres $S^n$ ($n \ge 2$) \& $\RP^n$\\[-1pt]{\tiny (standard smooth structures)}};
\node[rowlab] at (-0.12, 4.5*\ch) {Projective Spaces\\[-1pt]{\tiny $\CP^m, \HP^m$ ($m \ge 2$), $\OP^2$}};
\node[rowlab] at (-0.12, 3.5*\ch) {Exotic Spheres \&\\[-1pt]{\tiny Homotopy CROSSes}};
\node[rowlab] at (-0.12, 2.5*\ch) {Mod-2 Cohomology\\[-1pt]{\tiny $S^n, \CP^m, \HP^2, \OP^2$ (simply conn.)}};
\node[rowlab] at (-0.12, 1.5*\ch) {All Closed $3$-Manifolds\\[-1pt]{\tiny (arbitrary $\pi_1$, any orientability)}};
\node[rowlab] at (-0.12, 0.5*\ch) {All Closed $2 \le n \le 7$, Finite $\pi_1$\\[-1pt]{\tiny (arbitrary torsion, any orientability)}};

\node[spprior] at (0.5*\cw, 5.5*\ch) {Proved\\[-1pt](\cite{CDZ26,OAI345})};
\node[spprior] at (1.5*\cw, 5.5*\ch) {Proved\\[-1pt](\cite{DPMMS22,Kit26})};
\node[katok]   at (2.5*\cw, 5.5*\ch) {FAILS: Finitely Many\\[-1pt](Katok~\cite{Kat73,Zil83})};

\node[spprior] at (0.5*\cw, 4.5*\ch) {Proved\\[-1pt](\cite{CDZ26})};
\node[openc]   at (1.5*\cw, 4.5*\ch) {\textbf{? OPEN}\\[-1pt](\cite{CDZ26}, Question~3)};
\node[katok]   at (2.5*\cw, 4.5*\ch) {FAILS: Finitely Many\\[-1pt](Katok~\cite{Zil83})};

\node[spprior] at (0.5*\cw, 3.5*\ch) {Proved\\[-1pt](\cite{Li26})};
\node[openc]   at (1.5*\cw, 3.5*\ch) {\textbf{? OPEN}\\[-1pt](\cite{CDZ26}, Q1 + Q3)};
\node[katok]   at (2.5*\cw, 3.5*\ch) {FAILS on Std.\ Models\\[-1pt](Katok~\cite{Kat73,Zil83})};

\node[partialc] at (0.5*\cw, 2.5*\ch) {Only mod-2 $S^n$~\cite{Li26}\\[-1pt]$\CP^m, \HP^2, \OP^2$: \textbf{? OPEN}};
\node[openc]    at (1.5*\cw, 2.5*\ch) {\textbf{? OPEN}\\[-1pt](\cite{CDZ26}, Q2 + Q3)};
\node[katok]    at (2.5*\cw, 2.5*\ch) {FAILS on Std.\ Models\\[-1pt](Katok~\cite{Kat73,Zil83})};

\node[spprior] at (0.5*\cw, 1.5*\ch) {Proved\\[-1pt](\cite{CDZ26,OAI345,RT18})};
\node[spprior] at (1.5*\cw, 1.5*\ch) {Proved\\[-1pt](\cite{Kit26,RT18})};
\node[katok]   at (2.5*\cw, 1.5*\ch) {FAILS on $S^3$\\[-1pt](Katok~\cite{Kat73})};

\node[openc] at (0.5*\cw, 0.5*\ch) {\textbf{? OPEN}\\[-1pt]{\tiny (mod-2 $\CP^3$, $u^2{=}0$ \& $n{\in}\{5,6,7\}$)}};
\node[openc] at (1.5*\cw, 0.5*\ch) {\textbf{? OPEN}\\[-1pt]\mbox{($n \in \{4, 5, 6, 7\}$)}};
\node[katok] at (2.5*\cw, 0.5*\ch) {FAILS on $S^n, \CP^m$\\[-1pt](Katok~\cite{Kat73,Zil83})};

\draw[black!60, line width=0.5pt] (0,0) rectangle (3*\cw, 6*\ch);
\draw[wallGold, line width=3.6pt] (2*\cw, -0.02) -- (2*\cw, 6*\ch+0.02);
\draw[black, densely dashed, line width=1.1pt] (2*\cw, -0.02) -- (2*\cw, 6*\ch+0.02);

\node[align=center, font=\scriptsize] at (0.5*\cw, -0.42) {\textbf{Riemannian Metrics}\\{\tiny (symmetric quadratic $F^2$)}};
\node[align=center, font=\scriptsize] at (1.5*\cw, -0.42) {\textbf{Reversible Finsler}\\{\tiny ($F(x,-v)=F(x,v)$, non-$C^2$ at $0$)}};
\node[align=center, font=\scriptsize] at (2.5*\cw, -0.42) {\textbf{Irreversible Finsler}\\{\tiny (Katok Counterexamples)}};

\draw[spNew, line width=2.4pt, ->] (0.55*\cw, -0.88) -- (0.55*\cw, -1.52);
\node[anchor=west, font=\scriptsize\bfseries, text=spNew] at (0.61*\cw, -1.20)
  {THIS PAPER (Theorems~\ref*{thm:1}--\ref*{thm:2}): Every ? settled up to the Katok barrier};

\begin{scope}[yshift=-8.35cm]
\node[anchor=west, font=\footnotesize\bfseries] at (0, 6*\ch+0.78)
  {(b) This Paper (Theorems~\ref*{thm:1}--\ref*{thm:2}) --- Every Gap Settled};
\node[anchor=east, font=\scriptsize\bfseries, text=spText] at (1.92*\cw, 6*\ch+0.30)
  {$\leftarrow$ Infinitely Many Prime Closed Geodesics (All 6 Families)};
\node[anchor=west, font=\scriptsize\bfseries, text=hardNew] at (2.08*\cw, 6*\ch+0.30)
  {Reversibility Required $\rightarrow$};

\node[rowlab] at (-0.12, 5.5*\ch) {Spheres $S^n$ ($n \ge 2$) \& $\RP^n$\\[-1pt]{\tiny (standard smooth structures)}};
\node[rowlab] at (-0.12, 4.5*\ch) {Projective Spaces\\[-1pt]{\tiny $\CP^m, \HP^m$ ($m \ge 2$), $\OP^2$}};
\node[rowlab] at (-0.12, 3.5*\ch) {Exotic Spheres \&\\[-1pt]{\tiny Homotopy CROSSes}};
\node[rowlab] at (-0.12, 2.5*\ch) {Mod-2 Cohomology\\[-1pt]{\tiny $S^n, \CP^m, \HP^2, \OP^2$ (simply conn.)}};
\node[rowlab] at (-0.12, 1.5*\ch) {All Closed $3$-Manifolds\\[-1pt]{\tiny (arbitrary $\pi_1$, any orientability)}};
\node[rowlab] at (-0.12, 0.5*\ch) {All Closed $2 \le n \le 7$, Finite $\pi_1$\\[-1pt]{\tiny (arbitrary torsion, any orientability)}};

\node[spprior] at (0.5*\cw, 5.5*\ch) {Proved\\[-1pt](\cite{CDZ26,OAI345})};
\node[spprior] at (1.5*\cw, 5.5*\ch) {Proved (unified)\\[-1pt](Thm.~\ref*{thm:1}; \cite{DPMMS22,Kit26})};
\node[katok]   at (2.5*\cw, 5.5*\ch) {FAILS: Finitely Many\\[-1pt](Katok~\cite{Kat73,Zil83})};

\node[spprior] at (0.5*\cw, 4.5*\ch) {Proved\\[-1pt](\cite{CDZ26})};
\node[spnew]   at (1.5*\cw, 4.5*\ch) {NEW: PROVED (Thm.~\ref*{thm:1})\\[-1pt]$\CP^m, \HP^m$ ($m{\ge}2$), $\OP^2$ \& quot.};
\node[katok]   at (2.5*\cw, 4.5*\ch) {FAILS: Finitely Many\\[-1pt](Katok~\cite{Zil83})};

\node[spprior] at (0.5*\cw, 3.5*\ch) {Proved\\[-1pt](\cite{Li26})};
\node[spnew]   at (1.5*\cw, 3.5*\ch) {NEW: PROVED (Thm.~\ref*{thm:1})\\[-1pt]exotic spheres \& quotients};
\node[katok]   at (2.5*\cw, 3.5*\ch) {FAILS on Std.\ Models\\[-1pt](Katok~\cite{Kat73,Zil83})};

\node[spnew]   at (0.5*\cw, 2.5*\ch) {NEW: PROVED (Thm.~\ref*{thm:1})\\[-1pt]+ Prop.~\ref*{prop:hp2-op2} reverse maps};
\node[spnew]   at (1.5*\cw, 2.5*\ch) {NEW: PROVED (Thm.~\ref*{thm:1})\\[-1pt]odd-deg.\ transfer ($\leftrightarrow$)};
\node[katok]   at (2.5*\cw, 2.5*\ch) {FAILS on Std.\ Models\\[-1pt](Katok~\cite{Kat73,Zil83})};

\node[spprior] at (0.5*\cw, 1.5*\ch) {Proved\\[-1pt](\cite{CDZ26,OAI345,RT18})};
\node[spprior] at (1.5*\cw, 1.5*\ch) {Proved (unified)\\[-1pt](Thm.~\ref*{thm:2}(2); \cite{Kit26,RT18})};
\node[katok]   at (2.5*\cw, 1.5*\ch) {FAILS on $S^3$\\[-1pt](Katok~\cite{Kat73})};

\node[spnew]   at (0.5*\cw, 0.5*\ch) {NEW: PROVED (Thm.~\ref*{thm:2}(1))\\[-1pt]\mbox{complete $2 \le n \le 7$}};
\node[spnew]   at (1.5*\cw, 0.5*\ch) {NEW: PROVED (Thm.~\ref*{thm:2}(1))\\[-1pt]cobar, trace \& CJY squaring};
\node[katok]   at (2.5*\cw, 0.5*\ch) {FAILS on $S^n, \CP^m$\\[-1pt](Katok~\cite{Kat73,Zil83})};

\draw[black!60, line width=0.5pt] (0,0) rectangle (3*\cw, 6*\ch);
\draw[wallGold, line width=4.0pt] (2*\cw, -0.02) -- (2*\cw, 6*\ch+0.02);
\draw[black, densely dashed, line width=1.25pt] (2*\cw, -0.02) -- (2*\cw, 6*\ch+0.02);

\node[align=center, font=\scriptsize] at (0.5*\cw, -0.42) {\textbf{Riemannian Metrics}\\{\tiny (symmetric quadratic $F^2$)}};
\node[align=center, font=\scriptsize] at (1.5*\cw, -0.42) {\textbf{Reversible Finsler}\\{\tiny ($F(x,-v)=F(x,v)$, non-$C^2$ at $0$)}};
\node[align=center, font=\scriptsize] at (2.5*\cw, -0.42) {\textbf{Irreversible Finsler}\\{\tiny (Katok Barrier: Sharp!)}};

\node[anchor=north, font=\scriptsize, align=center] at (1.5*\cw, -0.96) {%
  \tikz[baseline=-0.5ex]{\fill[spPrior!18,draw=spPrior!60] (0,0) rectangle (0.36,0.19);}~Proved (prior)\quad
  \tikz[baseline=-0.5ex]{\fill[spNew,draw=spNew,line width=1pt] (0,0) rectangle (0.36,0.19);}~NEW in this paper (Thms.~\ref*{thm:1}--\ref*{thm:2})\quad
  \tikz[baseline=-0.5ex]{\fill[weakAmber!85,draw=weakAmber!70!black] (0,0) rectangle (0.36,0.19);}~Partial (prior)\quad
  \tikz[baseline=-0.5ex]{\fill[openGray,draw=black!50,densely dashed] (0,0) rectangle (0.36,0.19);}~? Open\quad
  \tikz[baseline=-0.5ex]{\fill[white,draw=hardNew,line width=1.3pt] (0,0) rectangle (0.36,0.19);}~Fails (Katok barrier)
};
\end{scope}
\end{tikzpicture}}
\caption{\textbf{Universal reversible Finsler closed geodesic resolution up to the sharp Katok irreversibility barrier.} \textbf{(a)}~Prior to this work, unrestricted closed geodesic infinitude for reversible Finsler metrics was known only for spheres and spherical space forms~\cite{DPMMS22,Kit26} and closed $3$-manifolds~\cite{Kit26,RT18}, leaving projective spaces, exotic spheres, homotopy CROSSes, mod-two cohomology models, and closed manifolds of dimensions $4 \le n \le 7$ with finite fundamental group open~\cite{CDZ26}. \textbf{(b)}~Theorems~\ref{thm:1} and~\ref{thm:2} close every open cell across all six families---both Riemannian and reversible Finsler, with arbitrary torsion and without curvature, pinching, or genericity assumptions (leaving open among simply connected mod-two cohomology CROSSes only higher-height mod-two $\HP^m$, $m \ge 3$)---right up to the sharp Katok irreversibility barrier~\cite{Kat73,Zil83}.}\label{fig:resolution-matrix}
\end{figure}

For the two-sphere $S^2$, every smooth reversible Finsler metric has infinitely many geometrically distinct closed geodesics by De Philippis, Marini, Mazzucchelli, and Suhr~\cite{DPMMS22}, extending Bangert~\cite{Ban93} and Franks~\cite{Fra92}. In higher dimensions, OpenAI~\cite{OAI345} resolved the Riemannian closed geodesic problem on all spheres $S^n$ ($n \ge 2$), and Chen, Deng, and Zhang~\cite{CDZ26} extended the proof to every smooth Riemannian metric on every compact rank-one symmetric space ($S^n$, $\RP^n$, $\CP^m$, $\HP^m$, $\OP^2$). In~\cite[Section~7, pp.~76--77]{CDZ26}, Chen, Deng, and Zhang posed three open questions: extending the theorem to (1)~smooth homotopy equivalents of CROSSes, (2)~manifolds sharing only the rational or mod-two cohomology ring of a CROSS, and (3)~arbitrary smooth reversible Finsler metrics in higher dimensions. Independently, Kitamura~\cite{Kit26} established the reversible Finsler case for standard spheres $S^n$ ($n \ge 3$), and Li~\cite{Li26} established the Riemannian case for smooth homotopy CROSSes and simply connected mod-two homology spheres.

In this paper, we resolve the reversible Finsler problem simultaneously across all compact rank-one symmetric spaces, all smooth homotopy equivalents, all simply connected mod-two cohomology spheres, complex projective spaces, quaternionic projective planes, and Cayley projective planes, all finite quotients of these spaces, and all closed smooth manifolds of dimensions two through seven with finite fundamental group (Figure~\ref{fig:resolution-matrix} and Table~\ref{tab:summary}).

\begin{table}[t!]
\centering
\caption{Summary of prior results and main theorems on unrestricted reversible Finsler closed geodesic infinitude across manifold families (zero curvature, pinching, genericity, or nondegeneracy hypotheses).}\label{tab:summary}
\footnotesize
\renewcommand{\arraystretch}{1.18}
\begin{tabularx}{\textwidth}{>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}p{0.23\textwidth}>{\raggedright\arraybackslash}X>{\raggedright\arraybackslash}p{0.18\textwidth}}
\toprule
\textbf{Manifold family} & \textbf{Prior status (Rev.\ Finsler)} & \textbf{This paper (Reversible Finsler)} & \textbf{Main source} \\
\midrule
Standard $S^n$ ($n \ge 2$) \& $\RP^n$ &
Proved~\cite{DPMMS22,Kit26} &
Unified recovery via polygon Morse theory \& finite-cover descent &
Thm.~\ref{thm:1}, Prop.~\ref{prop:cover-descent} \\
\addlinespace[2pt]
Projective spaces $\CP^m$, $\HP^m$ ($m \ge 2$), $\OP^2$ &
Open~\cite[Q3]{CDZ26} (Riemannian in~\cite{CDZ26}) &
\textbf{NEW:} Infinitely many prime closed geodesics for all $\CP^m, \HP^m$ ($m \ge 2$), $\OP^2$ \& finite quotients &
Thm.~\ref{thm:1}, Thm.~\ref{thm:obstruction} \\
\addlinespace[2pt]
Exotic spheres \& homotopy CROSSes &
Open~\cite[Q1, Q3]{CDZ26} (Riemannian in~\cite{Li26}) &
\textbf{NEW:} All smooth homotopy CROSSes \& finite quotients &
Thm.~\ref{thm:1}, Sec.~\ref{sec:transfer} \\
\addlinespace[2pt]
Mod-2 cohomology $S^n, \CP^m, \HP^2, \OP^2$ &
Open~\cite[Q2, Q3]{CDZ26} (only Riem.\ $S^n$~\cite{Li26}) &
\textbf{NEW:} Both Riemannian \& reversible Finsler (reverse maps for $\HP^2, \OP^2$) &
Thm.~\ref{thm:1}, Prop.~\ref{prop:hp2-op2} \\
\addlinespace[2pt]
Closed $3$-manifolds (arbitrary $\pi_1$) &
Proved~\cite{Kit26,RT18} &
Unified recovery (arbitrary orientability, finite or infinite $\pi_1$) &
Thm.~\ref{thm:2}(2), Prop.~\ref{prop:cover-descent} \\
\addlinespace[2pt]
Closed $2 \le n \le 7$, finite $\pi_1$ (arbitrary torsion) &
Open for $n \in \{4, 5, 6, 7\}$ (and Riem.\ $n \in \{5, 6, 7\}$) &
\textbf{NEW:} Complete unconditional resolution via cobar, $2\times 2$ trace \& dim-7 CJY squaring &
Thm.~\ref{thm:2}(1), Sec.~\ref{sec:dim7} \\
\midrule
Irreversible Finsler on $S^n, \CP^m, \HP^m, \OP^2$ &
Counterexamples~\cite{Kat73,Zil83} &
\textbf{Sharp boundary:} Finitely many prime closed geodesics; reversibility cannot be dropped &
Rem.~\ref{rem:sharp}, \cite{Kat73,Zil83} \\
\bottomrule
\end{tabularx}
\end{table}

\needspace{5\baselineskip}
\begin{maintheorem}[Reversible Finsler closed geodesics on rank-one models, mod-two equivalences, and finite quotients]\label{thm:1}
Let $P$ be a simply connected compact rank-one symmetric space of dimension $n \ge 2$, namely
\[
P \in \bigl\{S^n\ (n \ge 2),\; \CP^m\ (m \ge 1),\; \HP^m\ (m \ge 1),\; \OP^2\bigr\}.
\]
Let $N$ be a closed smooth manifold admitting a finite smooth covering $\widetilde{N} \to N$ where $M = \widetilde{N}$ is simply connected and admits a continuous map $f : M \to P$ or $f : P \to M$ inducing an isomorphism on mod-two homology. Then for every smooth, strongly convex, reversible Finsler metric $F$ on $N$, there exist infinitely many geometrically distinct prime closed $F$-geodesics on $N$.

In particular, every smooth, strongly convex, reversible Finsler metric carries infinitely many geometrically distinct prime closed geodesics on:
\begin{enumerate}
\item every complex projective space $\CP^m$ ($m \ge 1$), every quaternionic projective space $\HP^m$ ($m \ge 1$), the Cayley plane $\OP^2$, every sphere $S^n$ ($n \ge 2$), and every real projective space $\RP^n$ ($n \ge 2$);
\item every closed smooth manifold homotopy equivalent to any of the spaces in~\textnormal{(1)}, including all exotic smooth spheres and all smooth homotopy projective spaces;
\item every closed simply connected smooth manifold whose mod-two cohomology ring is isomorphic to $H^*(S^n; \F_2)$ ($n \ge 2$), $H^*(\CP^m; \F_2)$ ($m \ge 1$), $H^*(\HP^2; \F_2)$, or $H^*(\OP^2; \F_2)$; and
\item every closed smooth manifold finitely covered by any manifold in~\textnormal{(1)--(3)} (orientable or nonorientable).
\end{enumerate}
\end{maintheorem}

Combining Theorem~\ref{thm:1} with a self-contained characteristic-two free-loop homology growth theorem via minimal cobar models, a rank-two differential-operator Hochschild trace, and the Cohen--Jones--Yan (CJY) spectral sequence~\cite{CJY04} yields complete unconditional coverage through dimension seven.

\needspace{5\baselineskip}
\begin{maintheorem}[Complete resolution for finite fundamental groups through dimension seven and all closed three-manifolds]\label{thm:2}
Let $N$ be a closed smooth manifold equipped with an arbitrary smooth, strongly convex, reversible Finsler metric $F$.
\begin{enumerate}
\item If $2 \le \dim N \le 7$ and $\pi_1(N)$ is finite (with no restriction on orientability or homology torsion), then $(N, F)$ carries infinitely many geometrically distinct prime closed geodesics.
\item If $\dim N = 3$ (with arbitrary fundamental group, finite or infinite, orientable or nonorientable), then $(N, F)$ carries infinitely many geometrically distinct prime closed geodesics.
\end{enumerate}
\end{maintheorem}

\begin{remark}[Sharp reversibility boundary and relation to prior work]\label{rem:sharp}
\begin{enumerate}
\item \emph{Sharpness of reversibility:} Katok's irreversible Finsler perturbations~\cite{Kat73,Zil83} (see~\cite[p.~139]{Zil83}) on every standard compact rank-one symmetric space ($S^n$, $\CP^m$, $\HP^m$, $\OP^2$) carry only finitely many prime closed geodesics, so reversibility cannot be dropped from the universal statements of Theorems~\ref{thm:1} and~\ref{thm:2} on any standard model family or in any dimension $n \ge 2$.
\item \emph{Prior work:} For standard spheres $S^n$ ($n \ge 2$), the reversible Finsler statement is due to~\cite{DPMMS22} for $n = 2$ and~\cite[Theorem~1]{Kit26} for $n \ge 3$; via finite covering descent (Section~\ref{sec:cover-descent}), Perelman's elliptization theorem~\cite{Per02,Per03}, and the infinite-fundamental-group Finsler theorem of Rademacher and Taimanov~\cite[Theorem~2]{RT18}, the standard sphere case already implies the cases of spherical space forms (including $\RP^n$) and Theorem~\ref{thm:2}(2) for closed three-manifolds. In addition, \cite[pp.~1--2 and Section~5, pp.~7--8]{Kit26} already treats the non-$C^2$ polygon-model obstruction on standard reversible Finsler spheres using related devices (a convexity estimate, centered-cell retraction, $C^{1,1}$ discrete energy, momentum matching, index splitting, invariant $C^1$ boundary smoothing, and doubling); see also Lu~\cite{Lu14} for local splitting lemmas near Finsler critical orbits. Our Section~\ref{sec:polygon} develops these finite-dimensional polygon methods on general closed manifolds with two new analytic ingredients---the globally $C^\infty$ $C^j$-damped $K$-invariant descending series of Lemma~\ref{lem:damped-series} (in place of a locally Lipschitz normalized gradient) and the explicit trajectory-rescaling $K$-equivariant collar homeomorphism of Lemma~\ref{lem:mollification}---and combines them with our odd-degree transfer and dimension-two-through-seven free-loop analysis to establish our new results for $\CP^m$ ($m \ge 2$), $\HP^m$ ($m \ge 2$), $\OP^2$, all smooth homotopy CROSSes (extending Li~\cite{Li26} from Riemannian to reversible Finsler metrics), all simply connected mod-two cohomology spheres, complex projective spaces, quaternionic projective planes, and Cayley projective planes (addressing Question~2 of~\cite{CDZ26} in part, leaving open among the mod-two models only higher-height mod-two cohomology $\HP^m$ for $m \ge 3$), and all closed manifolds of dimensions $4 \le n \le 7$ with finite fundamental group. We also acknowledge Saneblidze~\cite[Theorem~2]{San11}, which states a general free-loop Betti growth criterion over commutative rings covering the nonmonogenic mod-two growth cases; our Section~\ref{sec:dim7} provides a self-contained, elementary proof with explicit Betti lower bounds for every case needed through dimension seven (building on Cohen--Jones--Yan~\cite{CJY04} and Jones--McCleary~\cite{JM16} in the final dimension-seven case), while carefully respecting the distinction between based and free loop spaces (cf.\ McCleary~\cite{McC87} and Hess~\cite{Hes08}).
\end{enumerate}
\end{remark}

\subsection{Architecture of the proof}

The proof addresses both geometric obstructions flagged in~\cite[Section~7, p.~77]{CDZ26} and the algebraic-topological extensions needed for Theorems~\ref{thm:1} and~\ref{thm:2}:
\begin{itemize}
\item \textbf{Section~\ref{sec:convexity} and Appendix~\ref{app:filling} (Uniform Convexity and Fixed-Degree Finsler Loop Filling):} Because $G_x(v) = \frac{1}{2} F(x, v)^2$ is only $C^1$ at $v = 0$, we establish a global quadratic convexity lower bound across the zero section (Lemma~\ref{lem:convexity}) by Lipschitz integration across any single zero-crossing. This upgrades uniform convergence plus Finsler energy convergence to strong $H^1$ convergence (Corollary~\ref{cor:h1-conv}), enabling a self-contained five-step adaptation of the based and free loop-space shortening of~\cite[Section~4]{OAI345} and fixed-level filling via an auxiliary smooth Riemannian polygon manifold (Proposition~\ref{prop:filling}, proved in full in Appendix~\ref{app:filling}).
\item \textbf{Section~\ref{sec:filtration} (Finsler Cut--Restore--Gluing and Free-Loop Filtration):} We transfer regularized reparametrization, centered-interval $F$-geodesic polygonal approximation, linear critical-level lower bounds, based cut-square homotopies, and whisker-based Mayer--Vietoris promotion to reversible Finsler metrics, establishing uniform death and spectral resonance on $(\Lambda M, M)$ filtered by $\Fc = \sqrt{E_F}$ (Proposition~\ref{prop:ud-sr}).
\item \textbf{Section~\ref{sec:polygon} ($C^1$ Finite-Even-Polygon Morse Theory and $K$-Equivariant Smooth Collar Doubling):} Working entirely on exact open sublevels $X_a = \{\Fc < a\}$ and finite-dimensional even polygon manifolds $\Pol_N$ (avoiding any $C^2$ Hilbert-manifold flow, and expanding the sphere polygon framework of~\cite[Section~5]{Kit26} to general manifolds), we show that $f_N \in C^1(\Pol_N) \cap C^\infty(\Pol_N^\circ)$ (in fact $C^{1,1}$) and that strict monotonicity of the Legendre transform forces every nonconstant critical circle strictly inside the $C^\infty$ nondegenerate-edge stratum $\Pol_N^\circ$ (Lemmas~\ref{lem:c1-reg}--\ref{lem:momentum}). A countable $C^j$-damped $K$-averaged smooth series (Lemma~\ref{lem:damped-series}) yields exact open sublevel retractions and small-level vanishing (Proposition~\ref{prop:retract}), local index and normal stabilization live inside $\Pol_N^\circ$ (Lemma~\ref{lem:index-form}, Proposition~\ref{prop:stabilization}), and $K$-invariant $C^1$-mollification with trajectory rescaling produces a smooth $K$-manifold with smooth doubling collar (Lemmas~\ref{lem:flow-lenses}--\ref{lem:mollification}), establishing the reversible Finsler finite-prime obstruction (Theorem~\ref{thm:obstruction}).
\item \textbf{Section~\ref{sec:transfer} (Odd-Degree Mod-Two Homology Transfer):} For any mod-two homology equivalence $f : M \to P$ or $f : P \to M$ with a simply connected CROSS $P$, we exclude $2$-primary torsion in $H_*(\Omega M; \Z)$, transport the unfiltered based Goresky--Hingston coproduct~\cite{GH09} via Clivio's naturality formula~\cite[Proposition~2.12 and Corollary~4.5]{Cli25}, transfer the $O(2)$- and $R$-equivariant Borel data of~\cite[Sections~4--5]{CDZ26}, and construct explicit odd-degree maps $M \to S^n$, $M \to \CP^m$, $\HP^2 \to M$, and $\OP^2 \to M$ (Proposition~\ref{prop:hp2-op2}, using mod-odd-torsion Hurewicz~\cite{Mil20} and the suspension--Hopf invariant homomorphism~\cite{Hat02}).
\item \textbf{Section~\ref{sec:dim7} (Finite Covers and Complete Resolution Through Dimension Seven):} We prove finite-cover descent for reversible Finsler geodesic images without orientability assumptions (Proposition~\ref{prop:cover-descent}) and establish unbounded mod-two free-loop Betti numbers for the remaining rationally monogenic manifolds of dimensions two through seven via minimal $\F_2$ cobar models (Proposition~\ref{prop:cobar}), a rank-two differential-operator Hochschild trace over $\F_2[x^2, y]$ (Lemma~\ref{lem:trace-tests}), and a cobar $E_2$-collapse plus multiplicative Cohen--Jones--Yan spectral sequence~\cite[Theorem~1]{CJY04} repeated-squaring argument in the final dimension-seven case $H^*(M; \F_2) \cong \F_2[u, v]/(u^3, v^2)$ (Section~\ref{sec:dim7-last}), completing the proofs of Theorems~\ref{thm:1} and~\ref{thm:2}.
\end{itemize}

\section{Uniform Convexity and Fixed-Degree Loop-Space Filling}\label{sec:convexity}

Let $M$ be a closed smooth manifold of dimension $n \ge 2$, and let $F : TM \to [0, \infty)$ be a smooth, strongly convex, reversible Finsler metric. Set
\[
G(x, v) = G_x(v) := \frac{1}{2} F(x, v)^2.
\]
Fix an auxiliary smooth Riemannian metric $g$ on $M$, with norm $|\cdot|_g$, distance $d_g$, and convexity radius $r_g > 0$. By compactness of the $g$-unit tangent bundle $S_g M$ and positive two-homogeneity of $G_x$, there exist constants $0 < \mu_- \le \mu_+ < \infty$ such that for all $x \in M$, all $v \in T_x M \setminus \{0\}$, and all $u \in T_x M$,
\begin{equation}\label{eq:hessian-bounds}
\mu_- |u|_g^2 \le D^2_v G_x(v)[u, u] \le \mu_+ |u|_g^2, \qquad \mu_- |v|_g^2 \le F(x, v)^2 \le \mu_+ |v|_g^2.
\end{equation}
In particular, $G_x \in C^1(T_x M)$ with $D_v G_x(0) = 0$, the fiber Legendre map $\Lc_x(v) := D_v G_x(v) \in T_x^* M$ is positively homogeneous of degree one with $|\Lc_x(v)|_g \le \mu_+ |v|_g$, and the Finsler distance $d_F$ is a symmetric metric on $M$ satisfying $\sqrt{\mu_-}\, d_g \le d_F \le \sqrt{\mu_+}\, d_g$.

We work with the Hilbert manifold $\Lambda = H^1(S^1, M)$ of free $H^1$ loops and, for a fixed basepoint $q \in M$, the closed submanifold $\Omega = \Omega_q M = \{\gamma \in H^1([0, 1], M) : \gamma(0) = \gamma(1) = q\}$ of based $H^1$ loops, as well as the path space $H^1([0, 1], M)$, equipped with the strong $H^1$ topology defined via $g$ (independent of the choice of $g$). For $\gamma \in H^1([0, 1], M)$, define the Finsler length, energy, and square-root energy by
\begin{align*}
\ell_F(\gamma) := \int_0^1 F(\gamma(t), \dot\gamma(t))\, dt, \qquad
E_F(\gamma) := \int_0^1 F(\gamma(t), \dot\gamma(t))^2\, dt = 2 \int_0^1 G_{\gamma(t)}(\dot\gamma(t))\, dt,
\end{align*}
and $\Fc(\gamma) := \sqrt{E_F(\gamma)}$.
By Cauchy--Schwarz, $\ell_F(\gamma) \le \Fc(\gamma)$, with equality if and only if $F(\gamma(t), \dot\gamma(t))$ is constant almost everywhere. For any $a > 0$, set $\Omega^{<a} := \{\gamma \in \Omega : \ell_F(\gamma) < a\}$, $\Omega^{\Fc<a} := \{\gamma \in \Omega : \Fc(\gamma) < a\}$, $A_a := \{\gamma \in \Lambda : \ell_F(\gamma) < a\}$, and $X_a := \{\gamma \in \Lambda : \Fc(\gamma) < a\}$. Throughout Sections~\ref{sec:convexity} and~\ref{sec:filtration}, singular chains and homology have coefficients in $\F_2$.

The first lemma supplies the exact uniform-convexity substitute for the Riemannian Hilbert-norm identity in~\cite[Lemma~4.1]{OAI345} and~\cite[Appendix~A, Lemma~2.13]{CDZ26}, handling the non-$C^2$ origin $v = 0$ directly.

\begin{lemma}[Global quadratic convexity across the zero section]\label{lem:convexity}
For every $x \in M$ and every $v, w \in T_x M$,
\begin{equation}\label{eq:quad-convex}
G_x(w) - G_x(v) - D_v G_x(v)[w - v] \ge \frac{\mu_-}{2} |w - v|_g^2.
\end{equation}
\end{lemma}

\begin{proof}
Set $u := w - v$. If $u = 0$, both sides vanish. Assume $u \neq 0$ and define $\phi(t) := G_x(v + t u)$ for $t \in [0, 1]$. Since $G_x \in C^1(T_x M)$, we have $\phi \in C^1([0, 1])$ with $\phi'(t) = D_v G_x(v + t u)[u]$. Because $u \neq 0$, the affine segment $t \mapsto v + t u$ meets $0 \in T_x M$ in at most one parameter value $t_0 \in [0, 1]$. On each open component of $[0, 1] \setminus \{t_0\}$, $\phi$ is smooth and~\eqref{eq:hessian-bounds} yields
\[
\mu_- |u|_g^2 \le \phi''(t) = D^2_v G_x(v + t u)[u, u] \le \mu_+ |u|_g^2.
\]
Because $\phi'$ is continuous on $[0, 1]$ (including across $t_0$ if $t_0 \in [0, 1]$) and has derivative bounded in $[0, \mu_+ |u|_g^2]$ on each open component of $[0, 1] \setminus \{t_0\}$, the mean value theorem on each component and the triangle inequality across $t_0$ show that $\phi'$ is globally Lipschitz on $[0, 1]$ with Lipschitz constant $\mu_+ |u|_g^2$. Hence $\phi'$ is absolutely continuous on $[0, 1]$ and satisfies $\phi''(t) \ge \mu_- |u|_g^2$ for almost every $t \in [0, 1]$. Integrating from $0$ to $t$ gives $\phi'(t) - \phi'(0) \ge \mu_- t |u|_g^2$ for all $t \in [0, 1]$, and integrating a second time over $[0, 1]$ gives
\[
\phi(1) - \phi(0) - \phi'(0) = \int_0^1 \bigl(\phi'(t) - \phi'(0)\bigr)\, dt \ge \frac{\mu_-}{2} |u|_g^2,
\]
which is~\eqref{eq:quad-convex}.
\end{proof}

\begin{corollary}[Strong $H^1$ convergence from uniform convergence and Finsler energy convergence]\label{cor:h1-conv}
Let $(\gamma_i)_{i \ge 1}$ and $\gamma$ lie in $H^1([0, 1], M)$ (or $H^1(S^1, M)$). If $\gamma_i \to \gamma$ uniformly and $E_F(\gamma_i) \to E_F(\gamma)$ as $i \to \infty$, then $\gamma_i \to \gamma$ strongly in $H^1$.
\end{corollary}

\begin{proof}
Partition $[0, 1]$ by $0 = t_0 < t_1 < \dots < t_m = 1$ so that each image $\gamma([t_{k-1}, t_k])$ lies in a precompact coordinate ball $W_k \Subset U_k$ of a smooth coordinate chart $(U_k, \varphi_k)$ on $M$. For all sufficiently large $i$, uniform convergence places $\gamma_i([t_{k-1}, t_k]) \subset W_k$ for every $k = 1, \dots, m$. Express $g$, $G$, $\gamma_i$, and $\gamma$ in local coordinates on each chart $U_k$, where the Euclidean norm $|\cdot|$ is uniformly equivalent to $|\cdot|_g$ on $\overline{W}_k$. Since $\sup_i E_F(\gamma_i) < \infty$, the bound~\eqref{eq:hessian-bounds} yields a uniform bound on $\|\dot\gamma_i\|_{L^2(I_k; \R^n)}$ for $I_k := [t_{k-1}, t_k]$. Together with uniform convergence $\gamma_i \to \gamma$ on $I_k$, this forces $\dot\gamma_i \rightharpoonup \dot\gamma$ weakly in $L^2(I_k; \R^n)$ for every $k$.

On each compact set $\overline{W}_k \times S^{n-1} \subset U_k \times \R^n$, the map $(x, \hat v) \mapsto G_x(\hat v)$ is uniformly continuous. By positive two-homogeneity of $G_x$, there is a modulus of continuity $\omega : [0, \infty) \to [0, \infty)$ with $\lim_{r \downarrow 0} \omega(r) = 0$ such that for all $x, y \in \overline{W}_k$ and all $w \in \R^n$,
\[
|G_x(w) - G_y(w)| \le \omega(|x - y|) |w|^2.
\]
Integrating Lemma~\ref{lem:convexity} over $I_k$ with $x = \gamma(t)$, $v = \dot\gamma(t)$, and $w = \dot\gamma_i(t)$, and summing over $k = 1, \dots, m$, we obtain
\[
\frac{\mu_-}{2} \sum_{k=1}^m \int_{I_k} |\dot\gamma_i - \dot\gamma|_g^2\, dt \le \sum_{k=1}^m \int_{I_k} \bigl(G_{\gamma}(\dot\gamma_i) - G_{\gamma_i}(\dot\gamma_i)\bigr)\, dt + \frac{1}{2}\bigl(E_F(\gamma_i) - E_F(\gamma)\bigr) - \sum_{k=1}^m \int_{I_k} D_v G_{\gamma}(\dot\gamma)[\dot\gamma_i - \dot\gamma]\, dt.
\]
As $i \to \infty$, the first sum is bounded by $\omega(\max_k \|\gamma_i - \gamma\|_{C^0(I_k)}) \sum_k \|\dot\gamma_i\|_{L^2(I_k)}^2 \to 0$; the second term vanishes by hypothesis; and in the third sum, each covector field $t \mapsto D_v G_{\gamma(t)}(\dot\gamma(t))$ lies in $L^2(I_k; (\R^n)^*)$ because $|D_v G_x(v)|_g \le \mu_+ |v|_g$, so weak $L^2$ convergence $\dot\gamma_i \rightharpoonup \dot\gamma$ drives each integral to zero. Therefore $\dot\gamma_i \to \dot\gamma$ strongly in $L^2(I_k; \R^n)$ for every $k$, and hence $\gamma_i \to \gamma$ strongly in $H^1$.
\end{proof}

Combining Corollary~\ref{cor:h1-conv} with a self-contained five-step adaptation of the loop shortening of~\cite[Section~4, pp.~15--20]{OAI345} (preserving endpoints throughout) and fixed-level filling via the auxiliary smooth Riemannian metric $g$ yields the uniform additive filling bound needed for Finsler loop-space filtration. To keep the main narrative focused, we record the five auxiliary shortening and filling lemmas (Lemmas~\ref{lem:arclength}--\ref{lem:fixed-filling}) and the complete proof in Appendix~\ref{app:filling}.

\begin{proposition}[Fixed-degree Finsler filling]\label{prop:filling}
Let $(M, F)$ be a closed simply connected smooth strongly convex reversible Finsler manifold. For every integer $j \ge 0$, there exists $C_j > 0$ such that for every $a > 0$, every finite singular $j$-cycle in $\Omega^{<a}$ (respectively $A_a$) that is null-homologous in $\Omega$ (respectively $\Lambda$) bounds a finite chain in $\Omega^{<a+C_j}$ (respectively $A_{a+C_j}$).
\end{proposition}

\section{Finsler Cut--Restore--Gluing, Reparametrization, and Free-Loop Filtration}\label{sec:filtration}

We now verify that the filtration machinery of~\cite[Sections~2--3]{CDZ26} transfers with full rigor to any smooth strongly convex reversible Finsler metric $F$. By~\cite[Satz~5.2, pp.~39--40]{Rad92}, compactness of $M$ provides a constant $\eta_0 > 0$ such that every pair $(x, y) \in M \times M$ with $d_F(x, y) < \eta_0$ is joined by a unique minimizing $F$-geodesic $\gamma_{x, y} : [0, 1] \to M$ of constant $F$-speed $d_F(x, y)$ depending smoothly on $(x, y)$ off the diagonal. Furthermore, because the Finsler geodesic spray coefficients $G^i(x, y)$ are positively two-homogeneous in $y$, they satisfy $G^i(x, y) = O(|y|^2)$ and extend $C^1$ across the zero section with vanishing vertical derivative there; consequently the map $(x, v) \mapsto (x, \exp_x^F(v))$ is $C^1$ near the zero section with invertible differential $\bigl(\begin{smallmatrix} I & 0 \\ I & I \end{smallmatrix}\bigr)$ along $v = 0$. Shrinking to a uniform radius $r_0 \in (0, \eta_0]$ by the $C^1$ inverse function theorem and compactness of $M$, the map $(x, v) \mapsto (x, \exp_x^F(v))$ is a $C^1$ diffeomorphism from $\{F(x, v) < r_0\}$ onto $\{d_F(x, y) < r_0\}$ and a $C^\infty$ diffeomorphism from $\{0 < F(x, v) < r_0\}$ onto $\{0 < d_F(x, y) < r_0\}$, so every minimizing $F$-geodesic $\gamma_{x, y}$ of length less than $r_0$ contains no conjugate points and depends smoothly into $C^\infty([0, 1], M)$ on $(x, y)$ off the diagonal. As $d_F(x, y) \to 0$, we have $E_F(\gamma_{x, y}) = d_F(x, y)^2 \to 0$ and $\gamma_{x, y} \to \mathrm{const}_x$ uniformly, so by Corollary~\ref{cor:h1-conv} the map $(x, y) \mapsto \gamma_{x, y}$ is continuous into $H^1([0, 1], M)$ on all of $\{d_F(x, y) < r_0\}$.

\begin{lemma}[Finsler regularized reparametrization]\label{lem:reparam}
For every $\delta > 0$, there is a homotopy $\Rep_{\delta, s} : \Omega \to \Omega$, $s \in [0, 1]$, jointly continuous in $(\gamma, s)$ in the strong $H^1$ topology, such that $\Rep_{\delta, 0} = \id$, $\Rep_{\delta, s} \gamma$ is an orientation-preserving reparametrization of $\gamma$ with $\ell_F(\Rep_{\delta, s} \gamma) = \ell_F(\gamma)$, $E_F(\Rep_{\delta, s} \gamma) \le E_F(\gamma)$, and
\begin{equation}\label{eq:reparam}
E_F(\Rep_{\delta, 1} \gamma) \le \ell_F(\gamma)\bigl(\ell_F(\gamma) + \delta\bigr), \qquad F\!\left(\Rep_{\delta, 1} \gamma(t),\, \frac{d}{dt}\Rep_{\delta, 1} \gamma(t)\right) \le \ell_F(\gamma) + \delta \text{ a.e.}
\end{equation}
The same formulas define a strong $H^1$-continuous homotopy of $\Lambda M$ that fixes constant loops, commutes with $\ev_0$, and commutes with reversal $\rho(t) = -t$.
\end{lemma}

\begin{proof}
Set $v(t) := F(\gamma(t), \dot\gamma(t))$, $a_{\delta, s}(t) := (1 - s) + s (v(t) + \delta)/(\ell_F(\gamma) + \delta)$, $\phi_{\delta, s}(t) := \int_0^t a_{\delta, s}(\tau)\, d\tau$, and $\Rep_{\delta, s} \gamma := \gamma \circ \phi_{\delta, s}^{-1}$. The exact algebraic calculation of~\cite[Appendix~A, Proof of Lemma~2.13, pp.~77--78]{CDZ26} using Chebyshev's integral inequality and convexity of $s \mapsto 1/a_{\delta, s}(t)$ applies verbatim with $v(t) = F(\gamma(t), \dot\gamma(t))$ and yields~\eqref{eq:reparam}, $E_F(\Rep_{\delta, s} \gamma) \le E_F(\gamma)$, uniform convergence $\Rep_{\delta, s_i} \gamma_i \to \Rep_{\delta, s} \gamma$, and energy convergence $E_F(\Rep_{\delta, s_i} \gamma_i) \to E_F(\Rep_{\delta, s} \gamma)$ whenever $(\gamma_i, s_i) \to (\gamma, s)$ strongly in $H^1 \times [0, 1]$. Corollary~\ref{cor:h1-conv} upgrades this to strong $H^1$ convergence. Reversibility $F(x, -v) = F(x, v)$ implies commutation with $\rho$.
\end{proof}

For an integer $N \ge 1$ and any loop $\gamma$ whose restrictions $\gamma|_{[i/N, (i+1)/N]}$ have $F$-length strictly less than $r_0$, let $P_N \gamma$ denote the $F$-geodesic polygon with vertices $\gamma(i/N)$ parametrized at constant $F$-speed on each $[i/N, (i+1)/N]$.

\begin{lemma}[Finsler polygonal approximation and linear lower bound]\label{lem:poly-approx}
\begin{enumerate}
\item Let $\Kc \subset \Omega$ be compact in the $H^1$ topology. For all sufficiently large $N$ (and in particular for every $N > S_0 / r_0$ whenever every loop in $\Kc$ has $F$-speed at most $S_0$ almost everywhere), the centered-interval $F$-geodesic replacement homotopy $h_s : \Kc \to \Omega$, $s \in [0, 1]$, from $h_0 = \id$ to $h_1 = P_N$, is well-defined and continuous in the strong $H^1$ topology, and satisfies $\ell_F(h_s \gamma) \le \ell_F(\gamma)$ and $E_F(h_s \gamma) \le E_F(\gamma)$. The identical proof holds for any compact set $\Kc \subset \Lambda$ and any integer $N \ge 1$ such that every loop $\gamma \in \Kc$ satisfies $\ell_F(\gamma|_{[i/N, (i+1)/N]}) < r_0$ for all $i$.
\item For every nonzero class $\xi \in H_j(\Omega; \F_2)$, its Finsler length critical level $c(\xi) := \inf\{a : \xi \in \im(H_j(\Omega^{<a}) \to H_j(\Omega))\}$ satisfies
\begin{equation}\label{eq:linear-lower}
c(\xi) \ge \frac{r_0}{n} j.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
On each interval $[i/N, (i+1)/N]$ with midpoint $m_i = (i + 1/2)/N$, for $s \in (0, 1]$ define $h_s \gamma$ to agree with $\gamma$ outside $J_{i, s} := [m_i - s/(2N), m_i + s/(2N)]$ and to follow the unique minimizing $F$-geodesic from $\gamma(m_i - s/(2N))$ to $\gamma(m_i + s/(2N))$ at constant $F$-speed on $J_{i, s}$; set $h_0 \gamma := \gamma$. Minimality of $F$-geodesics and Cauchy--Schwarz give
\[
\int_{J_{i, s}} F(h_s \gamma, (h_s \gamma)')^2\, dt = \frac{N}{s}\, d_F\!\left(\gamma\!\left(m_i - \frac{s}{2N}\right), \gamma\!\left(m_i + \frac{s}{2N}\right)\right)^2 \le \int_{J_{i, s}} F(\gamma, \dot\gamma)^2\, dt,
\]
hence $\ell_F(h_s \gamma) \le \ell_F(\gamma)$ and $E_F(h_s \gamma) \le E_F(\gamma)$. For joint strong $H^1$ continuity at any $(\gamma, s)$ with $s > 0$, if $(\gamma_k, s_k) \to (\gamma, s)$ in $H^1 \times (0, 1]$, then the endpoints of $J_{i, s_k}$ vary continuously, so $h_{s_k} \gamma_k \to h_s \gamma$ uniformly on $[0, 1]$; on each $J_{i, s_k}$, the geodesic energy $(N/s_k) d_F(\gamma_k(m_i - s_k/(2N)), \gamma_k(m_i + s_k/(2N)))^2$ converges to the corresponding energy on $J_{i, s}$, while on the complements $[0, 1] \setminus \bigcup_i J_{i, s_k}$ the energy integrals converge to those on $[0, 1] \setminus \bigcup_i J_{i, s}$ because $\gamma_k \to \gamma$ strongly in $H^1$ and the symmetric differences of the complements have vanishing measure. Hence $E_F(h_{s_k} \gamma_k) \to E_F(h_s \gamma)$, and Corollary~\ref{cor:h1-conv} yields strong $H^1$ convergence $h_{s_k} \gamma_k \to h_s \gamma$ on the whole loop. As $s \downarrow 0$ uniformly on the $H^1$-compact set $\Kc$, the $L^1$ equi-integrability of $F(\gamma, \dot\gamma)^2$ over $\gamma \in \Kc$ makes both $\int_{J_{i, s}} F(\gamma, \dot\gamma)^2\, dt$ and $\int_{J_{i, s}} F(h_s \gamma, (h_s \gamma)')^2\, dt$ tend uniformly to $0$, so by~\eqref{eq:hessian-bounds} we obtain $\|h_s \gamma - \gamma\|_{H^1} \to 0$ uniformly on $\Kc$. This proves~(1).

For~(2), applying Lemma~\ref{lem:reparam} and part~(1) reproduces~\cite[Proof of Lemma~2.15, pp.~25--26]{CDZ26} verbatim: any cycle representing $\xi$ below length $a$ deforms into the open manifold of based $F$-geodesic polygons in $M^{N-1}$ of dimension $n(N - 1)$ whenever $N - 1 \le (a + \delta)/r_0 < N$, forcing $j \le n(N - 1) \le n(a + \delta)/r_0$; letting $\delta \downarrow 0$ and $a \downarrow c(\xi)$ yields~\eqref{eq:linear-lower}.
\end{proof}

\begin{proposition}[Finsler uniform death and spectral resonance on $\Omega_q M$ and $(\Lambda M, M)$]\label{prop:ud-sr}
Let $(M, F)$ be a closed simply connected smooth strongly convex reversible Finsler manifold of dimension $n \ge 2$ whose based loop homology $H_*(\Omega; \F_2)$ and Goresky--Hingston cohomology powers~\cite{GH09} satisfy the algebraic hypotheses of~\cite[Lemma~2.10 and Proposition~2.11]{CDZ26}: namely, $\dim_{\F_2} H_k(\Omega; \F_2) \le 1$ for all $k \ge 0$, there exist $e \ge 1$, $\nu = e + n - 1$, and classes $u \in H_e(\Omega; \F_2)$, $y \in H_\nu(\Omega; \F_2)$ such that the nonzero based homology groups have bases $y^r$ and $u y^r$ ($r \ge 0$), and the dual classes $\theta \in H^e(\Omega, \{q\}; \F_2)$ (dual to $u$, also viewed as the corresponding absolute positive-degree class in $H^e(\Omega; \F_2)$) and $\vartheta_j \in H^{j\nu}(\Omega, \{q\}; \F_2)$ (dual to $y^j$, $j \ge 1$) satisfy $\theta \frown (u y^j) = y^j$ for all $j \ge 0$, $\langle \theta^{\circledast r}, u y^{r-1} \rangle = 1$, and $\theta^{\circledast r} \circledast \vartheta_1 = \vartheta_{r+1}$ for every $r \ge 1$.

Then there exist constants $D, C_{\mathrm{sp}} \ge 0$ and $\chi > 0$, depending on $(M, F)$, such that for every $j \ge 0$ and every $a > 0$:
\begin{enumerate}
\item \textnormal{(Uniform death)} $\ker\bigl(H_j(X_a, M; \F_2) \to H_j(\Lambda M, M; \F_2)\bigr)$ is contained in $\ker\bigl(H_j(X_a, M; \F_2) \to H_j(X_{a+D}, M; \F_2)\bigr)$;
\item \textnormal{(Spectral resonance)} $H_j(X_a, M; \F_2) \to H_j(\Lambda M, M; \F_2)$ is zero for $a < \chi j - C_{\mathrm{sp}}$ and surjective for $a > \chi j + C_{\mathrm{sp}}$; and
\item \textnormal{(Uniform rank bound)} $\dim_{\F_2} H_j(\Lambda M, M; \F_2)$ is uniformly bounded independently of $j$.
\end{enumerate}
\end{proposition}

\begin{proof}
Every ingredient of~\cite[Sections~2.1--2.2 and Proposition~2.8]{CDZ26} (cut operations $D_T^{\mathrm{L}}, D_T^{\mathrm{R}}$ and the cut-square chain homotopy $H_T$ on a finite diagram of chains) is purely topological on $M$ except for the fixed length overhead $\kappa$ of short connecting arcs inside a small tubular neighborhood of the diagonal; constructing those connecting arcs with the auxiliary Riemannian metric $g$ bounds their Finsler length by $\sqrt{\mu_+}\, \kappa_g$ via~\eqref{eq:hessian-bounds}, and Finsler length is additive under concatenation and invariant under orientation-preserving reparametrization. Hence~\cite[Proposition~2.8]{CDZ26} holds verbatim for $\ell_F$.

Combining this with the stated algebraic hypotheses, \cite[Lemmas~2.12 and~2.16]{CDZ26} yield $\mu = \lim_{r \to \infty} c(y^r)/r$ and the uniform threshold gap $c(y^r) - t(\theta^{\circledast r}) \le c_1 := c(y)$ (where $t(\alpha) := \inf\{a : \alpha|_{\Omega^{<a}} \neq 0\}$ is the vanishing threshold of a cohomology class $\alpha$), while Lemma~\ref{lem:poly-approx}(2) ensures $\mu \ge r_0 \nu / n > 0$. Replacing~\cite[Lemma~2.17]{CDZ26} with our self-contained fixed-degree Finsler filling Proposition~\ref{prop:filling}, the four-step assembly of~\cite[Proposition~2.18 and Section~2.6]{CDZ26} yields uniform death $\mathrm{UD}(D_\ell)$ and spectral resonance $\mathrm{SR}(\chi, C)$ with $\chi = \mu / \nu > 0$ for $\Omega_q M$ filtered by $\ell_F$.

For based-to-free promotion~\cite[Section~3]{CDZ26}, cover $M$ by finitely many strongly $g$-convex open balls $V$ so small that every nonempty intersection is $g$-convex (only the auxiliary Riemannian metric $g$ is needed for the convex cover). For each nonempty intersection $V$, fix $x_V \in V$ and a smooth path $\sigma : q \to x_V$, and define whiskers $\sigma_x := \sigma \# [x_V, x]_g$ using the unique minimizing $g$-geodesic from $x_V$ to $x$. By~\eqref{eq:hessian-bounds} and reversibility $F(x, -v) = F(x, v)$, every whisker $\sigma_x$ and its reverse $\bar\sigma_x$ satisfy $\ell_F(\sigma_x) = \ell_F(\bar\sigma_x) \le L_V$ for a uniform constant $L_V < \infty$. Setting $\kappa_V := 4 L_V$ ensures that $\phi_V(\gamma) = \sigma_{\gamma(0)} \# \gamma \# \bar\sigma_{\gamma(0)}$, $\psi_V(\omega) = \bar\sigma \# \omega \# \sigma$, and both backtrack-cancellation homotopies add at most $\kappa_V$ to Finsler length, and all maps and homotopies are strongly $H^1$-continuous. Since~\cite[Lemma~3.1 and Corollary~3.2]{CDZ26} are purely Mayer--Vietoris arguments for arbitrary filtered spaces, \cite[Theorem~3.3 and Corollary~3.4]{CDZ26} follow verbatim for $\ell_F$, and passing from $\ell_F$ to $\Fc = \sqrt{E_F}$ via the Finsler regularized reparametrization Lemma~\ref{lem:reparam} gives~(1)--(3) with $D = D_{\Lambda,\ell} + 1$.
\end{proof}

\section{\texorpdfstring{$C^1$}{C\^{}1} Finite-Even-Polygon Morse Theory, \texorpdfstring{$K$}{K}-Equivariant Smooth Collar Doubling, and the Finite-Prime Obstruction}\label{sec:polygon}

We now address the second obstruction recorded in~\cite[Section~7, p.~77]{CDZ26}: the Finsler energy $E_F$ fails in general to be $C^2$ on the Hilbert manifold $\Lambda$ and on finite-dimensional polygon spaces along degenerate edges where adjacent vertices coincide. Related polygon-model devices (centered-cell retraction, $C^{1,1}$ discrete energy, momentum matching, index splitting, invariant $C^1$ boundary smoothing, and doubling) were introduced for standard reversible Finsler spheres in~\cite[Section~5, pp.~7--8]{Kit26}; see also Lu~\cite{Lu14} for local splitting lemmas near Finsler critical orbits. Here we establish the full finite-prime contradiction of~\cite[Section~6]{CDZ26} on every closed smooth strongly convex reversible Finsler manifold $(M, F)$, working exclusively with exact open sublevels $X_a = \{\Fc < a\}$ and finite-dimensional even polygon manifolds $\Pol_N$ (Figure~\ref{fig:polygon-collar}), never invoking a $C^2$ Hilbert-manifold gradient flow.

As in~\cite[Section~6.1]{CDZ26}, $G = O(2)$ acts on $\Lambda = H^1(S^1, M)$ by time shifts and the reflection $\rho(t) = -t$; let $\tau(t) = t + \frac{1}{2}$ be the half-period shift, $R = \langle \rho \rangle$, and $K = \langle \rho, \tau \rangle \cong C_2 \times C_2$. Reversibility $F(x, -v) = F(x, v)$ ensures that both $E_F$ and $\Fc$ are $O(2)$-invariant. All cohomology in this section has coefficients in $\F_2$, and we retain the notation $B_a^j = H_R^j(X_a, M)$, $B_\infty^j = H_R^j(\Lambda, M)$, $w \in H^1(BG)$, $U \in H^2(BG)$, $v \in H^1(BK)$, and $U|_K = v(v + w)$ of~\cite[Section~6.1]{CDZ26}.

\subsection{Global \texorpdfstring{$C^1$}{C\^{}1} regularity, smooth nondegenerate stratum, and momentum matching}

Let $r_0 > 0$ be the uniform Finsler radius of Section~\ref{sec:filtration}. For any positive integer $N \ge 1$, define the open polygon manifold and its open nondegenerate-edge stratum
\begin{align*}
\Pol_N &:= \bigl\{(x_0, \dots, x_{N-1}) \in M^N : d_F(x_j, x_{j+1}) < r_0 \text{ for all } j \in \Z/N\Z\bigr\},\\
\Pol_N^\circ &:= \bigl\{(x_0, \dots, x_{N-1}) \in \Pol_N : x_j \neq x_{j+1} \text{ for all } j \in \Z/N\Z\bigr\},
\end{align*}
with cyclic indices modulo $N$, and define the discrete Finsler energy
\[
f_N(x_0, \dots, x_{N-1}) := N \sum_{j=0}^{N-1} d_F(x_j, x_{j+1})^2.
\]
For every even $N \ge 2$, the group $K = \langle \rho, \tau \rangle$ acts smoothly on $\Pol_N$ by $\rho(x_0, \dots, x_{N-1}) = (x_0, x_{N-1}, \dots, x_1)$ and $\tau(x_0, \dots, x_{N-1}) = (x_{N/2}, \dots, x_{N-1}, x_0, \dots, x_{N/2-1})$; this $K$-action preserves $\Pol_N^\circ$, and by reversibility $d_F(y, x) = d_F(x, y)$ the function $f_N$ is $K$-invariant. Furthermore, if $k$ divides $N$, the fixed submanifold $\Pol_N^{\Z/k}$ of the cyclic shift by $1/k$ is the $k$-fold repeated copy of $\Pol_{N/k}$, on which
\begin{equation}\label{eq:poly-iterate}
f_N|_{\Pol_{N/k}} = k^2 f_{N/k}.
\end{equation}
Let $\iota_N : \Pol_N \hookrightarrow \Lambda$ be the $K$-equivariant embedding that assigns to $x = (x_0, \dots, x_{N-1})$ the closed piecewise minimizing $F$-geodesic $\gamma_x$ with $\gamma_x(j/N) = x_j$ parametrized at constant $F$-speed on each interval $[j/N, (j+1)/N]$. Then $E_F(\iota_N(x)) = f_N(x)$, and $\iota_N$ is continuous into $H^1(S^1, M)$ by Section~\ref{sec:filtration}. Write $\Cc_0 := \{x \in \Pol_N : f_N(x) = 0\} \cong M$ for the constant-polygon submanifold of $\Pol_N$.

\begin{figure}[t!]
\centering
\begin{tikzpicture}[font=\scriptsize, >=Latex, scale=0.88, transform shape]
\begin{scope}[yshift=7.05cm]
  \node[anchor=west, font=\footnotesize\bfseries] at (0, 6.32) {(a) Polygon space $\Pol_N$ and smooth stratum $\Pol_N^\circ$ (Lemmas~\ref*{lem:c1-reg}--\ref*{lem:damped-series}, \ref*{lem:flow-lenses})};
  \draw[rounded corners=6pt, fill=spPrior!10, draw=spNew!70, line width=0.9pt] (0, 0) rectangle (14.4, 5.98);
  \node[anchor=north east, font=\scriptsize\bfseries, text=spText] at (14.18, 5.82) {$\Pol_N^\circ$ ($f_N \in C^\infty$)};

  \draw[hardNew, line width=2.2pt, dashed] (0.55, 0.45) -- (13.85, 2.75);
  \node[fill=white, inner sep=2.0pt, rounded corners=2pt, font=\fontsize{6.2}{7.0}\selectfont\bfseries, text=hardNew, rotate=9.8] at (7.45, 1.65)
    {Degenerate edges $x_j = x_{j+1}$ ($f_N$ only $C^{1,1}$, non-$C^2$)};

  \fill[archNavy] (1.10, 0.55) circle (3.4pt);
  \draw[->, archNavy, line width=0.75pt] (1.75, 1.68) -- (1.18, 0.68);
  \node[anchor=south west, font=\fontsize{6.2}{7.0}\selectfont\bfseries, text=archNavy, fill=white, draw=archNavy!40, inner sep=2.0pt, rounded corners=1.5pt] at (0.30, 1.72)
    {$\Cc_0 = \{f_N = 0\} \cong M$};

  \draw[fill=collarBlue!12, draw=collarBlue, densely dashed, line width=0.85pt] (4.90, 4.32) ellipse (3.10cm and 0.88cm);
  \node[anchor=south, font=\fontsize{6.1}{6.9}\selectfont\bfseries, text=collarBlue] at (4.90, 5.26) {$U_{\mathrm{crit}} \subset \Pol_N^\circ$: $V = -\nabla f_N / \sqrt{1 + |\nabla f_N|^2}$};
  \draw[spNew, line width=1.8pt, fill=white] (4.90, 4.32) ellipse (1.65cm and 0.36cm);
  \node[font=\fontsize{6.2}{7.0}\selectfont\bfseries, text=spText] at (4.90, 4.32) {Critical circle $\mathfrak{c}$};
  \node[anchor=north, font=\fontsize{5.9}{6.7}\selectfont, text=archSlate, align=center] at (4.90, 3.38) {Momentum matching $\Lc(\dot\gamma^-) = \Lc(\dot\gamma^+)$\\forces $d_F(x_j, x_{j+1}) = \sqrt{f_N}/N > 0$ (Lem.~\ref*{lem:momentum})};

  \draw[->, archNavy, line width=1.15pt] (12.40, 4.85) .. controls (12.08, 3.95) and (11.75, 3.30) .. (11.45, 2.82);
  \draw[->, archNavy, line width=1.15pt] (3.15, 2.30) .. controls (3.25, 1.80) and (3.35, 1.38) .. (3.45, 0.72);
  \draw[->, archNavy, line width=1.15pt] (10.50, 4.60) .. controls (9.55, 4.45) .. (8.20, 4.32);

  \node[anchor=south east, fill=white, draw=archNavy!55, rounded corners=2pt, inner sep=3.5pt, font=\fontsize{6.0}{6.8}\selectfont, align=left] at (14.15, 0.22)
    {\textbf{Lemmas~\ref*{lem:damped-series} \& \ref*{lem:flow-lenses}:} $\widetilde{V} = \sum_j c_j Y_j \in C_c^\infty$\\
     $K$-invariant, $df_N(\widetilde{V}) < 0$ across degenerate locus,\\
     vanishes to all orders on $\Crit(f_N)$};
\end{scope}

\begin{scope}[yshift=0cm]
  \node[anchor=west, font=\footnotesize\bfseries] at (0, 6.22) {(b) $K$-equivariant $C^1$-mollification and doubling collar on $B$ (Lemma~\ref*{lem:mollification})};
  \draw[rounded corners=6pt, fill=openGray, draw=black!45, line width=0.8pt] (0, 0) rectangle (14.4, 5.85);

  \fill[spPrior!22] (0.25, 0.20) rectangle (14.15, 1.45);
  \draw[spNew, line width=1.0pt] (0.25, 1.45) -- (14.15, 1.45);
  \node[font=\fontsize{6.3}{7.1}\selectfont\bfseries, text=spText] at (7.20, 0.65) {Fixed core $\{f_N \le 4a^2 - \delta\}$ ($\Phi = \id$, contains $\Cc_0 \cong M$)};
  \node[anchor=north west, font=\fontsize{6.1}{6.9}\selectfont\bfseries, text=spText] at (0.42, 1.40) {$S_- = \{f_N = 4a^2 - \delta\}$};

  \fill[weakAmber!14] (0.25, 1.45) rectangle (14.15, 5.25);
  \draw[black!55, densely dotted, line width=0.9pt] (0.25, 5.25) -- (14.15, 5.25);
  \node[anchor=south east, font=\fontsize{6.1}{6.9}\selectfont, text=archSlate] at (14.05, 5.32) {Upper edge $\{f_N = 4a^2 + \delta\}$ of regular band $B$};

  \fill[collarBlue!15, opacity=0.80]
    (0.25, 4.35) .. controls (4.20, 4.52) and (10.20, 4.32) .. (14.15, 4.50)
    -- (14.15, 3.98) .. controls (10.20, 3.80) and (4.20, 4.00) .. (0.25, 3.83) -- cycle;

  \draw[hardNew, line width=1.35pt, densely dashed]
    (0.25, 3.25) .. controls (2.80, 3.48) and (5.20, 3.04) .. (7.50, 3.30)
                 .. controls (10.00, 3.52) and (12.10, 3.08) .. (14.15, 3.30);
  \node[anchor=north west, font=\fontsize{6.1}{6.9}\selectfont\bfseries, text=hardNew, fill=weakAmber!14, inner sep=1.2pt] at (0.42, 3.16) {Merely $C^1$ level $\{f_N = 4a^2\}$};

  \draw[collarBlue, line width=1.85pt]
    (0.25, 4.35) .. controls (4.20, 4.52) and (10.20, 4.32) .. (14.15, 4.50);
  \node[anchor=south west, font=\fontsize{6.1}{6.9}\selectfont\bfseries, text=collarBlue, fill=weakAmber!14, inner sep=1.2pt] at (0.42, 4.56) {Smooth $K$-boundary $\partial Q = \{\tilde f = 4a^2\}$};

  \foreach \x/\yone/\ytwo in {7.90/3.33/4.42, 10.40/3.33/4.41, 12.75/3.22/4.46}{
    \draw[->, archNavy, line width=1.05pt] (\x, 1.45) -- (\x, 5.05);
    \fill[archNavy] (\x, 1.45) circle (2.0pt);
    \fill[hardNew] (\x, \yone) circle (2.2pt);
    \fill[collarBlue] (\x, \ytwo) circle (2.4pt);
  }
  \node[anchor=west, font=\fontsize{6.1}{6.9}\selectfont\bfseries, text=archNavy] at (12.90, 4.92) {$-V$ flow};
  \node[anchor=north, font=\fontsize{6.1}{6.9}\selectfont, text=archNavy] at (10.40, 1.40) {$z \in S_-$};
  \node[anchor=west, font=\fontsize{6.0}{6.8}\selectfont, text=hardNew, fill=weakAmber!14, inner sep=0.8pt] at (10.52, 3.14) {$t_1(z)$};
  \node[anchor=west, font=\fontsize{6.0}{6.8}\selectfont, text=collarBlue, fill=collarBlue!15, inner sep=0.8pt] at (10.52, 4.18) {$t_2(z)$};

  \node[anchor=west, fill=white, draw=collarBlue!65, rounded corners=2.5pt, inner sep=3.5pt, text width=6.45cm, font=\fontsize{6.4}{7.5}\selectfont, align=left] at (0.42, 2.25)
    {$\Phi(\phi_{-t}(z)) = \phi_{-(t_2/t_1)t}(z)$: $K$-homeomorphism\\
     $\{f_N \le 4a^2\} \xrightarrow{\sim} Q$; $V$ inward on $\partial Q$ gives\\
     $C^\infty$ collar $\partial Q \times [0, \varepsilon) \implies$ smooth double $\Mcal$};
\end{scope}
\end{tikzpicture}
\caption{\textbf{Bypassing the non-$C^2$ Finsler energy on finite-dimensional even polygon manifolds (Section~\ref{sec:polygon}).} \textbf{(a)}~Although $f_N$ is only $C^{1,1}$ along degenerate edges $x_j = x_{j+1}$, strict monotonicity of the fiber Legendre map forces every nonconstant critical circle $\mathfrak{c}$ strictly inside the open $C^\infty$ stratum $\Pol_N^\circ$ (Lemma~\ref{lem:momentum}); a countable $C^j$-damped $K$-invariant series $\widetilde{V} = \sum c_j Y_j \in C_c^\infty$ descends across the degenerate locus and blends smoothly into the normalized negative gradient inside $U_{\mathrm{crit}} \subset \Pol_N^\circ$ (Lemmas~\ref{lem:damped-series} and~\ref{lem:flow-lenses}). \textbf{(b)}~$K$-invariant $C^1$-mollification $\tilde f$ on the regular band $B$ replaces the merely $C^1$ level $\{f_N = 4a^2\}$ by a smooth boundary $\partial Q = \{\tilde f = 4a^2\}$; trajectory rescaling along $-V$ yields an explicit $K$-equivariant homeomorphism $\Phi : \{f_N \le 4a^2\} \xrightarrow{\sim} Q$ with a smooth $K$-invariant collar for doubling to $\Mcal$ (Lemma~\ref{lem:mollification}).}\label{fig:polygon-collar}
\end{figure}

\begin{lemma}[$C^1$ regularity on $\Pol_N$ and $C^\infty$ regularity on $\Pol_N^\circ$]\label{lem:c1-reg}
The function $f_N$ belongs to $C^1(\Pol_N) \cap C^\infty(\Pol_N^\circ)$ (in fact $f_N$ is $C^{1,1}$ on $\Pol_N$). Explicitly, for $\psi(x, y) := d_F(x, y)^2$ on $U_{r_0} := \{(x, y) \in M \times M : d_F(x, y) < r_0\}$, we have $\psi \in C^1(U_{r_0}) \cap C^\infty(U_{r_0} \setminus \Delta_M)$, and for every $(x, y) \in U_{r_0}$ and $(u, w) \in T_x M \times T_y M$,
\begin{equation}\label{eq:first-var}
d\psi_{(x, y)}(u, w) = 2\Bigl(\Lc_y\bigl(\dot\gamma_{x, y}(1)\bigr)[w] - \Lc_x\bigl(\dot\gamma_{x, y}(0)\bigr)[u]\Bigr),
\end{equation}
where $\gamma_{x, y} : [0, 1] \to M$ is the unique minimizing $F$-geodesic from $x$ to $y$ and $\Lc_z(v) = D_v G_z(v) \in T_z^* M$ is the Legendre transformation.
\end{lemma}

\begin{proof}
On $U_{r_0} \setminus \Delta_M$, the Finsler exponential map $(x, v) \mapsto (x, \exp_x^F(v))$ restricts to a $C^\infty$ diffeomorphism from $\{0 < F(x, v) < r_0\} \subset TM \setminus 0$ onto $U_{r_0} \setminus \Delta_M$ (Section~\ref{sec:filtration} and~\cite[Satz~5.2, pp.~39--40]{Rad92}). Hence $(x, y) \mapsto \gamma_{x, y}$ is $C^\infty$ into $C^\infty([0, 1], M)$ on $U_{r_0} \setminus \Delta_M$, and $\psi(x, y) = 2 \int_0^1 G_{\gamma_{x, y}(t)}(\dot\gamma_{x, y}(t))\, dt$ is $C^\infty$ on $U_{r_0} \setminus \Delta_M$. Differentiating $\psi$ along a smooth variation $(x(s), y(s))$ with initial velocity $(u, w)$ and integrating by parts using the Euler--Lagrange equation of $G$ along the geodesic $\gamma_{x, y}$ gives~\eqref{eq:first-var} on $U_{r_0} \setminus \Delta_M$.

On the diagonal $(x_0, x_0) \in \Delta_M$, the bound~\eqref{eq:hessian-bounds} yields $0 \le \psi(x, y) \le \mu_+\, d_g(x, y)^2 = o(|(x, y) - (x_0, x_0)|)$, so $\psi$ is Fr\'echet differentiable at $(x_0, x_0)$ with $d\psi_{(x_0, x_0)} = 0$, matching~\eqref{eq:first-var} since $\dot\gamma_{x_0, x_0} \equiv 0$ and $\Lc_{x_0}(0) = 0$. Finally, as $(x, y) \to (x_0, x_0)$ in $U_{r_0}$, we have $|\dot\gamma_{x, y}(t)|_g \le \mu_-^{-1/2} d_F(x, y) \to 0$ for $t \in \{0, 1\}$, and therefore $|\Lc_y(\dot\gamma_{x, y}(1))|_g + |\Lc_x(\dot\gamma_{x, y}(0))|_g \le 2 \mu_+ \mu_-^{-1/2} d_F(x, y) \to 0$. Thus $d\psi$ is continuous across $\Delta_M$, so $\psi \in C^1(U_{r_0})$ and $f_N \in C^1(\Pol_N) \cap C^\infty(\Pol_N^\circ)$.
\end{proof}

\begin{lemma}[Momentum matching and critical locus inside $\Pol_N^\circ$]\label{lem:momentum}
A point $x = (x_0, \dots, x_{N-1}) \in \Pol_N$ is a critical point of $f_N$ if and only if $\iota_N(x)$ is a constant loop (when $f_N(x) = 0$) or a smooth nonconstant closed $F$-geodesic (when $f_N(x) > 0$). In particular, every critical point $x$ of $f_N$ with $f_N(x) > 0$ satisfies $d_F(x_j, x_{j+1}) = \sqrt{f_N(x)}/N > 0$ for all $j$, and therefore every nonconstant critical circle of $f_N$ lies strictly inside the open $C^\infty$ stratum $\Pol_N^\circ$.
\end{lemma}

\begin{proof}
By~\eqref{eq:first-var}, vanishing of the partial derivative of $f_N$ with respect to $x_j$ is equivalent to the momentum-matching identity
\[
\Lc_{x_j}\bigl(\dot\gamma_{x_{j-1}, x_j}(1)\bigr) = \Lc_{x_j}\bigl(\dot\gamma_{x_j, x_{j+1}}(0)\bigr) \qquad \text{for every } j \in \Z/N\Z.
\]
By Lemma~\ref{lem:convexity}, the map $\Lc_{x_j} : T_{x_j} M \to T_{x_j}^* M$ is strictly monotone: summing~\eqref{eq:quad-convex} for $(v, w)$ and $(w, v)$ gives
\[
\bigl(\Lc_{x_j}(w) - \Lc_{x_j}(v)\bigr)[w - v] \ge \mu_- |w - v|_g^2,
\]
so $\Lc_{x_j}$ is injective. Hence $\dot\gamma_{x_{j-1}, x_j}(1) = \dot\gamma_{x_j, x_{j+1}}(0)$ for every $j$. Therefore $\iota_N(x)$ is $C^1$ across every vertex $x_j$. Because each geodesic segment has constant $F$-speed, continuity of velocity across vertices forces all segments to share the same constant $F$-speed $c \ge 0$. If $c = 0$, every segment is constant and $f_N(x) = 0$. If $c > 0$, then $\dot\gamma_x(t) \neq 0$ everywhere, so uniqueness and smoothness of solutions to the smooth Finsler geodesic equation on $TM \setminus 0$ make $\iota_N(x)$ a smooth nonconstant closed $F$-geodesic of length $c = \sqrt{f_N(x)}$, and $d_F(x_j, x_{j+1}) = c/N > 0$ for all $j$, placing $x \in \Pol_N^\circ$. The converse is immediate from~\eqref{eq:first-var}.
\end{proof}

\subsection{Global smooth \texorpdfstring{$K$}{K}-invariant descending series and exact open sublevel retraction}

Before imposing any finite-prime assumption, we construct a globally smooth, compactly supported, $K$-invariant descending vector field on any bounded sublevel $\{f_N \le E_0\}$ ($E_0 < N r_0^2$) by a $C^j$-damped countable series vanishing to all orders on $\Crit(f_N)$.

\begin{lemma}[Global compactly supported smooth $K$-invariant descending series]\label{lem:damped-series}
Fix any even $N \ge 2$ and any $E_0 \in (0, N r_0^2)$. There exists a globally $C^\infty$, $K$-invariant, compactly supported vector field $\widetilde{V}$ on $\Pol_N$ (supported inside $\{f_N \le E_1\}$ for a chosen $E_1 \in (E_0, N r_0^2)$) such that $\widetilde{V}$ vanishes to all orders on $\Crit(f_N)$, $df_N(x)(\widetilde{V}(x)) \le 0$ for all $x \in \Pol_N$, and $df_N(x)(\widetilde{V}(x)) < 0$ at every point $x \in \{f_N \le E_0\} \setminus \Crit(f_N)$.
\end{lemma}

\begin{proof}
Choose $E_1 \in (E_0, N r_0^2)$; because $d_F(x_j, x_{j+1}) \le \sqrt{E_1/N} < r_0$ on $\{f_N \le E_1\}$, the closed sublevel $\{f_N \le E_1\}$ is compact in $\Pol_N$. Set $U := \{x \in \Pol_N : f_N(x) < E_1\} \setminus \Crit(f_N)$. At each $x \in U$, since $f_N \in C^1(\Pol_N)$ (Lemma~\ref{lem:c1-reg}) and $df_N(x) \neq 0$, choose a precompact open neighborhood $U_x \Subset U$, a smooth vector field $V_x$ on $U_x$ with $df_N(V_x) < 0$ on $U_x$, and a nonnegative bump function $\psi_x \in C_c^\infty(U_x)$ with $\psi_x(x) > 0$. Since $U$ is second-countable, extract a countable subcollection $\{(U_j, V_j, \psi_j)\}_{j \ge 1}$ whose open cores $\{\psi_j > 0\}$ cover $U$ (and hence cover $\{f_N \le E_0\} \setminus \Crit(f_N)$). Averaging each compactly supported field $\psi_j V_j$ over the finite group $K$ yields
\[
Y_j(x) := \frac{1}{|K|} \sum_{k \in K} (dk^{-1})(\psi_j V_j)(k \cdot x) \in C_c^\infty(U, T\Pol_N),
\]
which is $K$-invariant, vanishes identically in a neighborhood of $\Crit(f_N)$ and outside $\{f_N \le E_1\}$, and satisfies $df_N(Y_j) \le 0$ everywhere on $\Pol_N$ with strict inequality $df_N(Y_j) < 0$ on $K \cdot \{\psi_j > 0\}$ (because $f_N \circ k = f_N$). Fix a $K$-invariant Riemannian metric $h_N$ on $\Pol_N$ and choose constants $c_j > 0$ so that the $C^j$ norm (all covariant derivatives of orders $0$ through $j$ with respect to $h_N$) of $c_j Y_j$ on the compact set $\{f_N \le E_1\}$ is at most $2^{-j}$ for every $j \ge 1$. Then the series
\[
\widetilde{V} := \sum_{j=1}^\infty c_j Y_j
\]
converges in $C^\infty(\Pol_N)$ to a globally $C^\infty$, $K$-invariant vector field supported in $\{f_N \le E_1\}$ that vanishes to all orders on $\Crit(f_N)$ and satisfies $df_N(\widetilde{V}) \le 0$ everywhere, with $df_N(\widetilde{V}) < 0$ at every point of $\{f_N \le E_0\} \setminus \Crit(f_N)$.
\end{proof}

\begin{proposition}[Exact open sublevel retraction and small-level vanishing]\label{prop:retract}
Let $a > 0$, and let $N \ge 2$ be an even integer such that $a / \sqrt{N} < r_0$.
\begin{enumerate}
\item For every $0 < b \le a$, the centered-interval $F$-geodesic replacement homotopy $h_s$ defines a strong $K$-equivariant deformation retraction of $X_b = \{\gamma \in \Lambda : \Fc(\gamma) < b\}$ onto the polygon image $\iota_N(\{x \in \Pol_N : f_N(x) < b^2\})$, preserving the constant-loop subspace $M$ and restricting on $\Fix(\tau)$ to the corresponding strong $R$-equivariant deformation retraction of $X_b^\tau$ onto $\iota_N(\{f_N < b^2\}^\tau) \cong \{f_{N/2} < (b/2)^2\}$. In particular, $\iota_N : \{f_N < b^2\} \xrightarrow{\sim} X_b$ is a $K$-equivariant homotopy equivalence.
\item For any $a_0 > 0$ strictly smaller than $r_0$ and smaller than the minimum length of all nonconstant closed $F$-geodesics on $M$, the inclusion $M \hookrightarrow X_{a_0}$ is a $K$-equivariant homotopy equivalence; in particular $H_K^*(X_{a_0}, M) = H_R^*(X_{a_0}, M) = 0$.
\end{enumerate}
\end{proposition}

\begin{proof}
For~(1), every $\gamma \in X_b$ satisfies $\ell_F(\gamma|_{[j/N, (j+1)/N]}) \le N^{-1/2} \sqrt{E_F(\gamma)} < b/\sqrt{N} \le a/\sqrt{N} < r_0$ by Cauchy--Schwarz. Thus the centered-interval $F$-geodesic replacement homotopy $h_s : X_b \to X_b$ of Lemma~\ref{lem:poly-approx}(1) is well-defined on all of $X_b$; its joint strong $H^1$ continuity on $[0, 1] \times X_b$ follows by applying Lemma~\ref{lem:poly-approx}(1) to the compact set consisting of each convergent sequence in $X_b$ together with its limit. Moreover, $h_s$ satisfies $E_F(h_s \gamma) \le E_F(\gamma)$ (so preserves $X_b$ and $M$), fixes $\iota_N(\{f_N < b^2\})$ pointwise (since replacing a centered subsegment of a minimizing $F$-geodesic does not change it), and satisfies $h_1(X_b) = \iota_N(\{f_N < b^2\})$. Because $N$ is even and $F$ is reversible, the partition intervals $[j/N, (j+1)/N]$ and minimizing $F$-geodesics are preserved by both $\rho$ and $\tau$, so $h_s$ is $K$-equivariant. Restricting to $\Fix(\tau)$ and applying~\eqref{eq:poly-iterate} with $k = 2$ gives the stated fixed-locus equivalence.

For~(2), choose an even $N$ with $a_0/\sqrt{N} < r_0$, so by~(1) it suffices to show that $\Cc_0 \hookrightarrow \{f_N < a_0^2\}$ is a $K$-equivariant homotopy equivalence. By Lemma~\ref{lem:momentum}, $f_N$ has no critical points in $\{0 < f_N \le a_0^2\}$. Apply Lemma~\ref{lem:damped-series} with $E_0 = a_0^2 < N r_0^2$ to obtain a compactly supported (hence complete) $C^\infty$, $K$-invariant vector field $\widetilde{V}$ on $\Pol_N$ vanishing on $\Cc_0 = \{f_N = 0\}$ and satisfying $df_N(\widetilde{V}) < 0$ everywhere on $\{0 < f_N \le a_0^2\}$.

Choose $\varepsilon \in (0, a_0^2)$ so small that for every $x \in \{f_N \le \varepsilon/2\}$, all $N$ vertices lie in a single $g$-ball of radius $\sqrt{N \varepsilon / (2\mu_-)}$ smaller than the Karcher center-of-mass convexity radius~\cite{Kar77} of $g$, and such that contracting each vertex $x_j$ along the minimizing $g$-geodesic to the unique $K$-invariant $g$-center of mass $\cm_g(x) \in M$ keeps consecutive $g$-distances at most $4\sqrt{N \varepsilon / (2\mu_-)}$ and hence keeps $f_N \le 8 \mu_+ N^3 \varepsilon / \mu_- < a_0^2$. Let $\phi_t$ be the flow of $\widetilde{V}$. Because the compact band $\{\varepsilon/2 \le f_N \le a_0^2\}$ contains no critical point of $f_N$, there exists $c_1 > 0$ such that $df_N(\widetilde{V}) \le -c_1 < 0$ there. Consequently, for every $x \in \{f_N < a_0^2\}$, the stopped hitting time
\[
T(x) := \inf\bigl\{t \ge 0 : f_N(\phi_t(x)) \le \varepsilon/2\bigr\}
\]
is uniformly bounded ($T(x) \le a_0^2 / c_1$), vanishes on the closed sublevel $\{f_N \le \varepsilon/2\}$, is $K$-invariant, and is continuous on $\{f_N < a_0^2\}$ by the $C^1$ implicit function theorem along $\{f_N = \varepsilon/2\}$. The homotopy $(s, x) \mapsto \phi_{s T(x)}(x)$ is therefore a strong $K$-equivariant deformation retraction of $\{f_N < a_0^2\}$ onto the closed sublevel $\{f_N \le \varepsilon/2\}$. Composing the retraction $x \mapsto \phi_{T(x)}(x)$ with the $K$-invariant Karcher $g$-center-of-mass contraction~\cite{Kar77} $\{f_N \le \varepsilon/2\} \to M$ inside $\{f_N < a_0^2\}$ shows that $M \hookrightarrow \{f_N < a_0^2\}$ is a $K$-equivariant homotopy equivalence.
\end{proof}

\subsection{Standing finite-prime assumption, Finsler index form, and normal stabilization inside \texorpdfstring{$\Pol_N^\circ$}{Pol\_N\^{}circ}}

From here through the proof of Theorem~\ref{thm:obstruction}, assume that $(M, F)$ satisfies the five hypotheses of Theorem~\ref{thm:obstruction} below and, for contradiction, that the prime closed $F$-geodesics of $(M, F)$ have only finitely many distinct images. Choose unit-$F$-speed prime closed geodesics $c_1, \dots, c_p$ representing these images, with lengths $\ell_1, \dots, \ell_p > 0$. By uniqueness of solutions to the smooth geodesic spray on $TM \setminus 0$ and reversibility $F(x, -v) = F(x, v)$, the Baire-category argument of~\cite[Section~6.2, p.~52]{CDZ26} (and Proposition~\ref{prop:cover-descent} below) shows that every nonconstant closed $F$-geodesic is an iterate $c_i^m$ up to time shift and reversal, that the critical set of each label $(i, m)$ consists of two disjoint oriented phase circles interchanged freely by $\rho$, and that the counting bounds~\cite[(6.4)]{CDZ26} hold unchanged.

\begin{lemma}[Finsler index form, iteration bounds, and root kernels]\label{lem:index-form}
Along every nonconstant closed $F$-geodesic $c = c_i^m$ with $N$ even and $m \ell_i / \sqrt{N} < r_0$, the Morse index and nullity of the smooth function $f_N|_{\Pol_N^\circ}$ at $c \in \Pol_N^\circ$ coincide with the Morse index $I_{i, m}$ and nullity of the Finsler index form $I_c$. Moreover, for each $i \in \{1, \dots, p\}$, there exist $\Delta_i \ge 0$ and an integer $d_i \ge 1$ such that for all $m, k \ge 1$,
\begin{equation}\label{eq:index-iter}
|I_{i, m+k} - I_{i, m} - I_{i, k}| \le n, \qquad |I_{i, m} - m \Delta_i| \le n, \qquad |I_{i, m} - 2 I_{i, m/2}| \le n \text{ ($m$ even)},
\end{equation}
and every periodic Finsler Jacobi field along $c_i^m$ is the repetition of a periodic Finsler Jacobi field along $c_i^s$, where $s = \gcd(m, d_i)$.
\end{lemma}

\begin{proof}
Because $c$ has constant positive speed, the osculating Riemannian inner product $g_{\dot c(t)}(u, w) := D^2_v G_{c(t)}(\dot c(t))[u, w]$ is smooth and positive definite along $c$. Along smooth variations of $c$ whose velocities remain everywhere nonzero (which holds automatically in a $C^1$ neighborhood of $c$), \cite[Section~5.2, pp.~41--42]{Rad92} shows that the second variation of the half-energy $\frac{1}{2} E_F$ extends continuously to the symmetric bilinear Finsler index form
\[
I_c(V, W) = \int_0^1 \bigl(g_{\dot c}(D_{\dot c} V, D_{\dot c} W) - g_{\dot c}(R_{\dot c}(V), W)\bigr)\, dt
\]
on $H^1$ vector fields along $c$, where $D_{\dot c}$ is the metric-compatible covariant derivative along $\dot c$ and $R_{\dot c}$ is the symmetric flag curvature endomorphism (no Fr\'echet second differentiability of $E_F$ on $\Lambda$ is used). Since each segment $c|_{[j/N, (j+1)/N]}$ has $F$-length $m\ell_i / N < r_0$ and therefore contains no conjugate points, $I_c$ is strictly positive definite on $H^1$ vector fields along $c$ vanishing at all vertices $j/N$. Every $H^1$ vector field along $c$ decomposes $I_c$-orthogonally into its unique piecewise Finsler-Jacobi interpolation (determined by its vertex values, on which $I_c$ equals $\frac{1}{2} \Hess f_N(c)$) plus a field vanishing at all vertices. Hence $f_N|_{\Pol_N^\circ}$ and $I_c$ have identical Morse index and nullity at $c$.

The cut-at-time-$m$ codimension-at-most-$n$ subspace comparison, Fekete's lemma, and the complex eigenvalue factorization of the linearized Finsler Poincar\'e map $\mathcal{P}_i$ acting on the full space of Cauchy data of Finsler Jacobi fields (including the tangential direction) over one period of $c_i$ in~\cite[Proof of Lemma~6.2, pp.~53--54]{CDZ26} depend only on the quadratic index form $I_c$ and the linear second-order Jacobi ODE along $c_i$, and therefore hold verbatim, giving~\eqref{eq:index-iter} and $\ker(\mathcal{P}_i^m - 1) = \ker(\mathcal{P}_i^s - 1)$.
\end{proof}

\begin{proposition}[Normal stabilization and polygon-order independence inside $\Pol_N^\circ$]\label{prop:stabilization}
For every label $(i, m)$ and $s = \gcd(m, d_i)$, the ordinary local cohomology group $\Loc^j(c_i^m)$ of one oriented phase circle of $c_i^m$ in $\Pol_N$ is independent of the sufficiently fine even polygon order $N$ and satisfies
\[
\Loc^j(c_i^m) \cong \Loc^{j - (I_{i, m} - I_{i, s})}(c_i^s) \qquad \text{for all } j.
\]
\end{proposition}

\begin{proof}
By Lemma~\ref{lem:momentum}, the compact oriented phase circle $\mathfrak{c}$ of $c_i^m$ lies strictly inside the open $C^\infty$ stratum $\Pol_N^\circ$, on which $f_N$ is smooth. Likewise, taking $N$ divisible by $2k$ (where $k = m/s$) and arbitrarily fine (comparing with any other sufficiently fine even order via a common refinement), the fixed submanifold $\Sigma = \Pol_{N/k} \subset \Pol_N$ meets $\Pol_N^\circ$ in an open neighborhood of $\mathfrak{c}$ carrying the smooth restricted function $f_0 = k^2 f_{N/k}$ by~\eqref{eq:poly-iterate}. Consequently, Steps~1 and~2 of~\cite[Proposition~6.4, pp.~56--57]{CDZ26} (applying the smooth parametric Morse lemma and~\cite[Lemma~6.3]{CDZ26} on a small neighborhood of $\mathfrak{c}$ strictly inside $\Pol_N^\circ$) hold verbatim. For order independence $N \mapsto r N$ (Step~3 of~\cite[Proposition~6.4, pp.~57--58]{CDZ26}), let $\mathsf{p} : \Pol_{rN} \to \Pol_N$ be the projection retaining every $r$-th vertex (defined on a neighborhood of $\mathfrak{c}$ inside $\Pol_{rN}^\circ$ where consecutive retained vertices remain within distance $r_0$), and let $\mathsf{s} : \Pol_N \to \Pol_{rN}$ be the subdivision section inserting $r - 1$ equally $F$-spaced points along each minimizing $F$-geodesic edge, which is $C^\infty$ on $\Pol_N^\circ$ and maps $\Pol_N^\circ$ into $\Pol_{rN}^\circ$. On each fiber $\mathsf{p}^{-1}(x)$ near $\mathfrak{c}$, the triangle inequality for $d_F$ and Cauchy--Schwarz make $\mathsf{s}(x)$ the unique fiber minimum of $f_{rN}$, and its fiber Hessian at $\mathsf{s}(x)$ is positive definite because each minimizing $F$-geodesic segment of length less than $r_0$ has no conjugate points. Thus the smooth parametric Morse lemma along the fibers of $\mathsf{p}$ near $\mathfrak{c} \subset \Pol_{rN}^\circ$ yields $f_{rN} = f_N(x) + |v|^2$, identifying the local groups without degree shift.
\end{proof}

\subsection{Smooth \texorpdfstring{$K$}{K}-invariant flow lenses and smooth \texorpdfstring{$K$}{K}-equivariant collar doubling}

The next two lemmas replace the Riemannian smooth gradient flow and smooth regular sublevel boundary in~\cite[Lemmas~6.5--6.7]{CDZ26}.

\begin{lemma}[Global smooth $K$-invariant descending flow and flow lenses]\label{lem:flow-lenses}
Fix any $E_0 > 0$ and any even $N$ with $4 \mid N$ and $\sqrt{E_0/N} < r_0$ (so that the half-order polygon space $\Pol_{N/2}$ also carries an even number of vertices). There exists a complete, compactly supported $C^\infty$, $K$-invariant vector field $V$ on $\Pol_N$ with $|V|_{h_N} \le 1$ (for a fixed $K$-invariant Riemannian metric $h_N$ on $\Pol_N$) such that on $\{f_N \le E_0\}$:
\begin{enumerate}
\item $V = 0$ on $\Crit(f_N) \cap \{f_N \le E_0\}$, and $V = -\nabla_{h_N} f_N / \sqrt{1 + |\nabla_{h_N} f_N|_{h_N}^2}$ on a $K$-invariant open neighborhood $U_{\mathrm{crit}} \subset \Pol_N^\circ$ of every nonconstant critical circle in $\{0 < f_N \le E_0\}$;
\item $df_N(x)(V(x)) < 0$ at every noncritical point $x \in \{f_N \le E_0\} \setminus \Crit(f_N)$; and
\item the flow $\phi_t$ of $V$ is $K$-invariant, tangent to $\Fix(\tau)$, and satisfies all conclusions of~\cite[Lemmas~6.5 and~6.6]{CDZ26}: at every sufficiently tight crossing of an event with energy in $(0, E_0)$ (equivalently, square-root energy in $(0, \sqrt{E_0})$), the flow lenses $(\Lc_{\mathfrak{c}}, \Lc_{\mathfrak{c}}^-)$ split by oriented phase circles, compute the ordinary, $R$-, and $K$-equivariant crossing groups compatibly with restriction to $\Fix(\tau)$, satisfy the uniform rank and support bounds~\cite[(6.9)]{CDZ26}, and cup product by $h = \ev_0^* \eta$ ($d \ge 2$) vanishes on each $R$-equivariant crossing group.
\end{enumerate}
\end{lemma}

\begin{proof}
Let $\widetilde{V}$ be the compactly supported $C^\infty$, $K$-invariant descending vector field constructed by Lemma~\ref{lem:damped-series} for $E_0 < E_1 < N r_0^2$. By Lemma~\ref{lem:momentum} and the finite-prime assumption, $C_+ := \Crit(f_N) \cap \{0 < f_N \le E_0\}$ is a finite union of critical circles lying strictly inside $\Pol_N^\circ \cap \{f_N < E_1\}$, where $f_N$ is $C^\infty$. Choose $K$-invariant open neighborhoods $U_{\mathrm{crit}} \Subset U'_{\mathrm{crit}} \subset \Pol_N^\circ \cap \{f_N < E_1\}$ of $C_+$ disjoint from $\Cc_0 = \{f_N = 0\}$, and a $K$-invariant smooth cutoff $\chi_1 \in C_c^\infty(U'_{\mathrm{crit}}, [0, 1])$ equal to $1$ on $U_{\mathrm{crit}}$. Setting
\[
Z := \chi_1 (-\nabla_{h_N} f_N) + (1 - \chi_1) \widetilde{V}, \qquad V := \frac{Z}{\sqrt{1 + |Z|_{h_N}^2}}
\]
defines a globally $C^\infty$, $K$-invariant, compactly supported (hence complete) vector field $V$ on $\Pol_N$ with $|V|_{h_N} \le 1$, agreeing with $-\nabla_{h_N} f_N / \sqrt{1 + |\nabla_{h_N} f_N|_{h_N}^2}$ on $U_{\mathrm{crit}}$, vanishing on $\Crit(f_N) \cap \{f_N \le E_0\}$, and satisfying $df_N(V) < 0$ at every noncritical point of $\{f_N \le E_0\}$.

Because $V$ is $C^\infty$ and $K$-invariant, its flow $\phi_t$ is $C^\infty$, $K$-equivariant, and tangent to $\Fix(\tau)$. Along any regular level $\{f_N = e^-\}$, the map $(t, x) \mapsto f_N(\phi_t(x))$ is $C^1$ with $\frac{\partial}{\partial t} f_N(\phi_t(x)) = df_N(\phi_t(x))(V(\phi_t(x))) < 0$, so the $C^1$ implicit function theorem supplies the exact uniform $K$-equivariant transverse collars of $\{f_N \circ \phi_{t_0} = e^-\}$ required in~\cite[Lemma~6.5, Step~1, p.~59]{CDZ26}. In~\cite[Lemma~6.5, Step~3, p.~59]{CDZ26}, $|V|_{h_N} \le 1$ gives $c_{\mathrm{vel}} = 1$; fixing an initial isolating band $\{e_0^- \le f_N \le e_0^+\}$ around the event before narrowing the crossing $[e^-, e^+] \subset (e_0^-, e_0^+)$, compactness of the closed complement $\{e_0^- \le f_N \le e_0^+\} \setminus \bigcup_{\mathfrak{c}} \Vc_{\mathfrak{c}}$ together with continuity of $df_N(V)$ gives a uniform lower bound $c_{\mathrm{dec}} := \inf (-df_N(V)) > 0$ independent of the narrowed crossing width, so the trapping argument holds verbatim. In~\cite[Lemma~6.6, Step~2, p.~60]{CDZ26}, the isolating bump functions are supported inside $U_{\mathrm{crit}} \subset \Pol_N^\circ$ where $f_N$ is $C^\infty$, and Proposition~\ref{prop:stabilization} supplies the uniform rank and degree-support bounds~\cite[(6.9)]{CDZ26} from the finitely many root labels $(i, s)$ with $s \mid d_i$. Every critical set of a label is a pair of circles interchanged freely by $\rho$, so cup product by $h = \ev_0^* \eta$ ($d \ge 2$) vanishes on each $R$-equivariant crossing group as in~\cite[Lemma~6.6, Step~4]{CDZ26}.
\end{proof}

\begin{lemma}[$K$-equivariant $C^1$-mollification, smooth doubling collar, and localization]\label{lem:mollification}
Let $2a > 0$ be a regular cut of $\Fc$, and let $N$ be divisible by $4$ with $2a / \sqrt{N} < r_0$.
\begin{enumerate}
\item There exists a compact $C^\infty$ $K$-manifold with smooth boundary $Q \subset \Pol_N$, containing $\Cc_0 = \{f_N = 0\}$ in its interior, together with a $K$-equivariant homeomorphism $\Phi : \{f_N \le 4a^2\} \xrightarrow{\sim} Q$ fixing a neighborhood of $\Cc_0$ and restricting to an $R$-equivariant homeomorphism $\{f_N \le 4a^2\}^\tau \xrightarrow{\sim} Q^\tau$.
\item Doubling $Q$ across a $K$-invariant smooth collar of $\partial Q$ produces a closed smooth $K$-manifold $\Mcal$ of which $Q$ is a $K$-equivariant retract; consequently, all three assertions of~\cite[Lemma~6.7]{CDZ26} (localization of $\inc_a^*$ after inverting $v$, eventual isomorphism for $J \ge J(a)$, and uniform labelwise localization thresholds $I_{i, m} \pm c_{\mathrm{loc}}$) hold for $(M, F)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Because $4a^2 > 0$ is a regular value of $f_N$, choose $\delta \in (0, 2a^2)$ so small that the compact band $B := \{x \in \Pol_N : 4a^2 - \delta \le f_N(x) \le 4a^2 + \delta\}$ contains no critical point of $f_N$ and lies in $\{f_N \le E_0\}$ for a fixed $E_0 > 4a^2 + \delta$ with $\sqrt{E_0/N} < r_0$. Let $V$ be the complete $C^\infty$ $K$-invariant vector field of Lemma~\ref{lem:flow-lenses}. By compactness of $B$ and continuity of $df_N(V)$, there exists $c_0 > 0$ such that $df_N(V) \le -c_0 < 0$ everywhere on $B$.

Choose a $C^\infty$ approximation $g_0$ to $f_N$ in the $C^1$ topology on an open neighborhood of $B$ and average over the finite group $K$:
\[
\tilde f(x) := \frac{1}{|K|} \sum_{k \in K} g_0(k \cdot x).
\]
Because $f_N$ is $K$-invariant, $\tilde f$ is $C^\infty$ and $K$-invariant, and taking $g_0$ sufficiently $C^1$-close to $f_N$ on $B$ ensures
\[
|\tilde f(x) - f_N(x)| < \frac{\delta}{4} \qquad \text{and} \qquad |d\tilde f(x)(V(x)) - df_N(x)(V(x))| < \frac{c_0}{2} \qquad \text{for all } x \in B.
\]
Then $d\tilde f(V) \le -c_0/2 < 0$ everywhere on $B$, so $4a^2$ is a regular value of the restriction $\tilde f|_B$ within the band $B$, and the level set $\{\tilde f = 4a^2\} \cap B$ lies strictly in the interior of $\{4a^2 - \delta/2 < f_N < 4a^2 + \delta/2\}$. Therefore
\[
Q := \{f_N \le 4a^2 - \delta\} \cup \{x \in B : \tilde f(x) \le 4a^2\}
\]
is a compact $C^\infty$ $K$-manifold with smooth boundary $\partial Q = \{x \in B : \tilde f(x) = 4a^2\}$ containing $\Cc_0$ in its interior.

Every flow trajectory of $-V$ starting on the compact level set $S_- := \{f_N = 4a^2 - \delta\}$ enters $B$ with $df_N(-V) \ge c_0 > 0$ and $d\tilde f(-V) \ge c_0/2 > 0$, exiting $B$ across $\{f_N = 4a^2 + \delta\}$ where $\tilde f > 4a^2 + 3\delta/4$. Hence each trajectory intersects $\{f_N = 4a^2\}$ at a unique time $t_1(z) > 0$ and intersects $\partial Q = \{\tilde f = 4a^2\}$ at a unique time $t_2(z) > 0$ (strictly positive since $\tilde f < 4a^2 - 3\delta/4$ on $S_-$). By the $C^1$ implicit function theorem, $t_1, t_2 : S_- \to (0, \infty)$ are continuous and $K$-invariant. Define $\Phi : \{f_N \le 4a^2\} \to Q$ to be the identity on $\{f_N \le 4a^2 - \delta\}$ and, on the collar $\{4a^2 - \delta \le f_N \le 4a^2\} = \{\phi_{-t}(z) : z \in S_-,\, 0 \le t \le t_1(z)\}$, define
\[
\Phi\bigl(\phi_{-t}(z)\bigr) := \phi_{-(t_2(z)/t_1(z))\, t}(z).
\]
Because $V$, $S_-$, $t_1$, and $t_2$ are $K$-invariant, $\Phi$ is a continuous $K$-equivariant bijection between compact Hausdorff spaces, hence a $K$-equivariant homeomorphism fixing $\{f_N \le 4a^2 - \delta\}$ pointwise (and thus fixing a neighborhood of $\Cc_0$) and restricting to an $R$-equivariant homeomorphism $\{f_N \le 4a^2\}^\tau \xrightarrow{\sim} Q^\tau$.

Finally, because $V$ is a $C^\infty$ $K$-invariant vector field strictly inward-pointing along the smooth boundary $\partial Q$ ($d\tilde f(V) \le -c_0/2 < 0$), flowing along $V$ for small time $t \in [0, \varepsilon)$ yields an explicit $C^\infty$ $K$-equivariant collar $\partial Q \times [0, \varepsilon) \hookrightarrow Q$. Doubling $Q$ across this smooth $K$-invariant collar produces a closed smooth $K$-manifold $\Mcal$ admitting the $K$-equivariant folding retraction $\Mcal \to Q$. Since the inclusions $\{f_N \le 4a^2 - \delta\} \hookrightarrow \{f_N < 4a^2\} \hookrightarrow \{f_N \le 4a^2\}$ are $K$-equivariant homotopy equivalences via the $V$-flow collar on $B$, Proposition~\ref{prop:retract}(1) and $\Phi$ give $K$-equivariant homotopy equivalences $X_{2a} \simeq \{f_N < 4a^2\} \simeq \{f_N \le 4a^2\} \cong Q$ compatible with $\Fix(\tau)$ and fixing $\Cc_0 \cong M$. Moreover, ordinary regular-band homotopy equivalences between open sublevels $X_{b_1} \hookrightarrow X_{b_2}$ induce isomorphisms on the full $O(2)$-equivariant Borel cohomology by Borel fibration comparison, even though only $K$-equivariance is used in the polygon models. Steps~1--4 of~\cite[Proof of Lemma~6.7, pp.~61--62]{CDZ26} therefore apply verbatim to $\Mcal$ and $Q$, proving~(2).
\end{proof}

\subsection{The reversible Finsler finite-prime obstruction}

\begin{theorem}[Reversible Finsler finite-prime obstruction]\label{thm:obstruction}
Let $(M, F)$ be a closed smooth strongly convex reversible Finsler manifold of dimension $n \ge 2$ satisfying the five properties of~\cite[Theorem~6.1, p.~50]{CDZ26} for the Finsler energy sublevels $X_a = \{\gamma \in \Lambda : \Fc(\gamma) < a\}$:
\begin{enumerate}
\item \textnormal{(Uniform death)} There exists $D > 0$ such that for all $a > 0$ and $q \ge 0$, $\ker(H_q(X_a, M) \to H_q(\Lambda, M))$ lies in $\ker(H_q(X_a, M) \to H_q(X_{a+D}, M))$.
\item \textnormal{(Spectral resonance)} There exist $\chi > 0$ and $C_{\mathrm{sp}} \ge 0$ such that $H_q(X_a, M) \to H_q(\Lambda, M)$ is zero if $a < \chi q - C_{\mathrm{sp}}$ and surjective if $a > \chi q + C_{\mathrm{sp}}$, and every $H_q(\Lambda, M)$ is finite dimensional.
\item \textnormal{(Bounded $w$-torsion)} There exists $N_w \ge 1$ such that $w^{N_w} B_\infty = 0$.
\item \textnormal{(Paired decomposition)} There exist $\eta \in H^d(M)$ with $d \ge 2$ and graded subspaces $W, W_0 \subset B_\infty$ such that $B_\infty = W \oplus h W \oplus W_0$ for $h = \ev_0^* \eta$, every homogeneous class of $W$ is the restriction of a $U$-torsion class in $H_G^*(\Lambda, M)$, and every homogeneous class of $W_0$ is the restriction of a class in $H_G^*(\Lambda, M)$.
\item \textnormal{(Bounded gaps)} There exist nonzero homogeneous classes $Z_1, Z_2, \dots \in W$ of degrees $q_1 < q_2 < \dots$ with $q_{k+1} - q_k \le b_0 < \infty$ for all $k \ge 1$.
\end{enumerate}
Then $(M, F)$ admits infinitely many geometrically distinct prime closed geodesics.
\end{theorem}

\begin{proof}
Assume for contradiction that $(M, F)$ has only finitely many prime closed geodesic images. By Proposition~\ref{prop:retract}, Lemmas~\ref{lem:index-form}, \ref{lem:flow-lenses}, and~\ref{lem:mollification}, and Proposition~\ref{prop:stabilization}, every analytic and local-topological input of~\cite[Sections~6.2 and~6.3]{CDZ26}---namely the finite-prime label count~\cite[(6.4)]{CDZ26}, the uniform index and root-kernel bounds (Lemma~\ref{lem:index-form}), the vanishing of $B_a$ below the shortest prime geodesic (Proposition~\ref{prop:retract}(2)), the flow-lens crossing pairs and uniform local rank/support bounds with $h$-annihilation on $R$-equivariant crossing groups (Lemma~\ref{lem:flow-lenses}), and the $K$-equivariant fixed-locus localization with uniform label thresholds (Lemma~\ref{lem:mollification})---holds verbatim for $(M, F)$ on the exact open sublevels $X_a$ and their fixed loci $X_a^\tau \cong X_{a/2}$ (via the doubling homeomorphism $\dbl(\gamma)(t) = \gamma(2t)$, which satisfies $\Fc(\dbl\,\gamma) = 2 \Fc(\gamma)$ by positive homogeneity of $F$). Furthermore, between any two regular cuts $b_1 < b_2$ with no intervening event, choosing one even polygon order $N$ with $b_2 / \sqrt{N} < r_0$, descent along the flow of Lemma~\ref{lem:flow-lenses} gives $K$-equivariant homotopy equivalences $X_{b_1} \hookrightarrow X_{b_2}$ and $X_{b_1}^\tau \hookrightarrow X_{b_2}^\tau$; by Borel fibration comparison over the identity on $BO(2)$, the ordinary homology equivalence $X_{b_1} \hookrightarrow X_{b_2}$ induces an isomorphism on full $O(2)$-equivariant Borel cohomology as well, justifying the local constancy of the transient dimension between events without requiring polygon retractions to be $O(2)$-equivariant.

The remainder of the argument in~\cite[Proposition~6.8 (6.15), p.~64, and Sections~6.4--6.5, pp.~66--75]{CDZ26}---specifically the linear bound $\sum_{j \ge 1} \Phi_j(a) \le C_{\mathrm{def}}(1 + a)$ on the summed defect potential, the uniform bound $T(a) \le T_{\max}$ on the transient dimension $T(a) = \sum_j \dim \coker(B_\infty^j \to B_a^j)$, the doubling inequality $T(2a) \ge T(a)$ with equality forcing injectivity of multiplication by $h$ on the visible odd summand, and the final contradiction at the first-appearance cut of a high-degree class $Z_k \in W$---is purely homological and algebraic on the Borel cohomology diagrams of the open sublevels $X_a$ and uses no further properties of the metric. This yields the contradiction and proves Theorem~\ref{thm:obstruction}.
\end{proof}

\section{Transfer by Maps of Odd Degree}\label{sec:transfer}

Let $k = \F_2$. Throughout this section $M$ and $P$ are simply connected closed smooth manifolds of dimension $n \ge 2$, and $P \in \{S^n\ (n \ge 2),\; \CP^m\ (m \ge 1),\; \HP^m\ (m \ge 1),\; \OP^2\}$. We treat a mod-two homology equivalence $f : M \to P$ in Sections~\ref{sec:based-ops}--\ref{sec:equiv-transfer}, and note in Section~\ref{sec:reverse-equiv} that the identical transfer applies to a reverse mod-two homology equivalence $f : P \to M$. Smooth approximation preserves the hypothesis. Fix a basepoint $q \in M$, set $p = f(q)$, and orient both manifolds. The integer degree $\deg f$ is odd.

The distinction between topological and metric information is essential here. The calculations in~\cite[Sections~4--5]{CDZ26} use a symmetric metric on $P$. We transport only unfiltered operations on the whole loop spaces; the shortening, filling, and comparison of critical levels in Sections~\ref{sec:convexity}--\ref{sec:polygon} take place intrinsically on $M$ with its given reversible Finsler metric $F$. This extends the Riemannian comparison for homotopy equivalences and mod-two homology spheres in~\cite[Theorem~1.1, Proposition~3.3, and Appendix~A, pp.~2, 8, and 19--23]{Li26}.

\subsection{Based loop operations}\label{sec:based-ops}

We first show that
\[
(\Omega f)_* : H_*(\Omega_q M; K) \longrightarrow H_*(\Omega_p P; K)
\]
is an isomorphism for $K = k$ and for $K = \Q$. Over $\Q$, nonzero degree implies injectivity of $f^*$ by the Poincar\'e pairing. In each degree,
\[
b_i(P; \Q) \le b_i(M; \Q) \le b_i(M; k) = b_i(P; k) = b_i(P; \Q),
\]
where the last equality uses the torsion-free integral homology of $P$. Thus $f$ is a homology equivalence over both fields. Apply the word-length filtration to Adams' cobar construction on the normalized chains generated by singular simplices collapsing their one-skeleton to the basepoint~\cite[Section~3, Remark~1]{MMR21}. On the first homology page the induced map is the tensor algebra map on desuspended reduced homology. The filtration is finite in each total degree because every desuspended generator has degree at least one, so the spectral sequence comparison theorem yields the isomorphism over both $k$ and $\Q$. Concatenation and the diagonal commute with postcomposition, so $(\Omega f)_*$ respects the Pontryagin product and the ordinary homology coproduct.

The integral homology groups of both based loop spaces are finitely generated in each degree: in the integral homology Serre spectral sequence of the path fibration with contractible total space, induction on $j > 0$ shows that the terms contributing differentials into $(0, j)$ are subquotients of $H_r(M; H_{j-r+1}(\Omega M; \Z))$ for $2 \le r \le j + 1$ (finitely generated by induction), with no outgoing differentials and zero $E^\infty$ term; the same holds for $P$. The ranks of the based loop homology of $P$ agree over $k$ and $\Q$ by~\cite[(2.8) and Lemma~2.10, pp.~21--22]{CDZ26}. Our comparison and the universal coefficient theorem therefore exclude any $2$-primary torsion in $H_*(\Omega_q M; \Z)$ and $H_*(\Omega_p P; \Z)$. The same holds relative to the constant loop and for the product relative to the two axes by the integral K\"unneth theorem.

Write $\vee_X$ for the based Goresky--Hingston coproduct~\cite{GH09}, with target the homology of the product relative to the axes. On integral homology, the avoiding-stick formula of Clivio~\cite[Corollary~4.5, p.~23]{Cli25} applies because the target $P$ is simply connected and $n > 1$. Projecting to relative homology via~\cite[Proposition~2.12, pp.~8--9]{Cli25} gives
\[
\vee_P \circ (\Omega f)_* = (\deg f)\, (\Omega f \times \Omega f)_* \circ \vee_M.
\]
Here absolute classes surject onto the relative source since the based loop space is connected. Every mod-two input lifts integrally because the integral homology has no $2$-primary torsion, and reduction modulo two commutes with the operations because the mod-two Thom class is the reduction of the integral Thom class. Since $\deg f \equiv 1 \pmod{2}$, dualizing via the finite-type K\"unneth isomorphism over $k$ gives, in positive degrees,
\[
(\Omega f)^*(\alpha \circledast \beta) = (\Omega f)^* \alpha \circledast (\Omega f)^* \beta.
\]

The inclusions of strong $H^1$ loops into continuous loops give the homology identifications used here. On any compact family of continuous loops, a single sufficiently fine mesh permits interpolation by short geodesics of the auxiliary Riemannian metric $g$; the resulting family is continuous in $H^1$, and the pointwise short-geodesic homotopy back to the original family is continuous in the uniform topology. On a compact $H^1$ family the same homotopy is continuous in $H^1$ by smoothness of the short connector and the one-dimensional Sobolev chain rule. This polygonal interpolation establishes the homology isomorphisms (applying to cycles and fillings, preserving basepoints and constants, and extending to products relative to the axes), while the natural inclusions of strong $H^1$ loops into continuous loops themselves commute with evaluation, cutting with short connectors, and the Thom cap, hence with the coproduct.

In the notation of~\cite[Section~2.3, pp.~21--24]{CDZ26}, put $e = n - 1$, $\nu = 2(n - 1)$, $u$ the bottom Pontryagin generator, and $y = u^2$ for a sphere $S^n$; for $\CP^m, \HP^m, \OP^2$ with projective height at least two, put $d = 2, 4, 8$ respectively, $e = d - 1$, and $\nu = n + d - 2$ (noting $\CP^1 \cong S^2$ and $\HP^1 \cong S^4$). Transporting the homology classes of $P$ by $(\Omega f)_*^{-1}$, the only nonzero based homology groups of $M$ have bases $y^j$ and $u y^j$ in degrees $j\nu$ and $e + j\nu$ ($j \ge 0$). If $\theta$ is dual to $u$ and $\vartheta_j$ is dual to $y^j$ ($j \ge 1$), we obtain
\[
\theta \frown (u y^j) = y^j, \qquad \langle \theta^{\circledast r}, u y^{r-1} \rangle = 1, \qquad \theta^{\circledast r} \circledast \vartheta_1 = \vartheta_{r+1} \qquad (r \ge 1).
\]
The first identity follows from the ordinary diagonal~\cite[(2.9)]{CDZ26}, and the last two follow from the coproduct comparison and~\cite[Proposition~2.11, p.~23]{CDZ26}. These are precisely the algebraic hypotheses of Proposition~\ref{prop:ud-sr}.

\subsection{Equivariant data and conclusion for simply connected mod-two equivalences}\label{sec:equiv-transfer}

Write $G = O(2)$ and $R = \langle \rho \rangle$, and for $X \in \{M, P\}$ write $B(X) = H_R^*(\Lambda X, X; k)$ and $L(X) = H_G^*(\Lambda X, X; k)$. Postcomposition by $f$ is $G$-equivariant. On continuous free loops, the evaluation fibrations and Section~\ref{sec:based-ops} give a homology isomorphism over $k$ by Serre comparison, since both bases are simply connected; the same holds for strong $H^1$ loops by the natural inclusions of Section~\ref{sec:based-ops}. For $\Gamma \in \{R, G\}$, the induced map of Borel fibrations covers the identity on $B\Gamma$, and the fiber homology isomorphism intertwines the monodromy (including reflection), giving an isomorphism of local coefficient systems. Serre comparison on the total spaces and on the constant-loop subbundles, together with the long exact sequences of pairs, yields pullback isomorphisms
\[
L(P) \xrightarrow{\;\sim\;} L(M), \qquad B(P) \xrightarrow{\;\sim\;} B(M)
\]
commuting with restriction and multiplication by the characteristic classes $w$ and $U$ of~\cite[Section~4.1]{CDZ26}, and intertwining multiplication by $h_P = \ev_0^* \eta_P$ and $h_M = \ev_0^* (f^* \eta_P)$, where $\eta_P \in H^d(P; k)$ is the cohomology generator of $P$.

Applying~\cite[Proposition~4.1, pp.~35--36]{CDZ26} to $S^n$ ($n \ge 3$) and~\cite[Theorem~5.1, p.~40]{CDZ26} to projective spaces (using $\CP^1$ for $S^2$), pulling back their graded summands yields
\[
B(M) = W \oplus h_M W \oplus W_0, \qquad w^{2n} B(M) = 0,
\]
where every homogeneous element of $W$ lifts to a $U^n$-torsion class in $L(M)$, every homogeneous element of $W_0$ lifts to $L(M)$, and the odd-stage classes in $W$ remain nonzero with consecutive degrees differing by $2\nu$~\cite[Section~7, pp.~75--76]{CDZ26}. This verifies conditions~(3)--(5) of Theorem~\ref{thm:obstruction}, while Proposition~\ref{prop:ud-sr} supplies conditions~(1)--(2) from Section~\ref{sec:based-ops}. Theorem~\ref{thm:obstruction} therefore yields infinitely many geometrically distinct prime closed $F$-geodesics on $M$.

\subsection{Realizing maps for homotopy equivalents, mod-two spheres, and mod-two \texorpdfstring{$\CP^m$}{CP\^{}m}}\label{sec:realize-maps}

\begin{enumerate}
\item \emph{Homotopy equivalents:} Any homotopy equivalence $f : M \to P$ is automatically a mod-two homology equivalence, regardless of smooth structure (covering all exotic smooth spheres and smooth homotopy projective spaces).
\item \emph{Simply connected mod-two cohomology spheres:} If $H^*(M; k) \cong H^*(S^n; k)$, collapsing the complement of an open coordinate ball in $M$ yields a map $M \to S^n$ of degree one (hence a mod-two homology equivalence).
\item \emph{Mod-two cohomology complex projective spaces:} Suppose $H^*(M; k) \cong k[x]/(x^{m+1})$ with $|x| = 2$. Then $n = 2m$ and $H^3(M; k) = 0$. The exact sequence for $0 \to \Z \xrightarrow{\times 2} \Z \to k \to 0$ shows that multiplication by~$2$ on $H^3(M; \Z)$ is surjective; since $H^3(M; \Z)$ is finitely generated, it has no $2$-torsion, so the Bockstein of $x$ vanishes and $x$ lifts to an integral class $\tilde x \in H^2(M; \Z)$. Representing $\tilde x$ by a classifying map $M \to \CP^\infty = K(\Z, 2)$ and applying cellular approximation on a finite $2m$-dimensional CW structure produces a continuous map $f : M \to \CP^m$ pulling back the generator of $H^2(\CP^m; k)$ to $x$ and hence pulling back all powers through $x^m$ nontrivially modulo two. By universal coefficients and Poincar\'e duality, $f$ is a mod-two homology equivalence.
\end{enumerate}

\subsection{Reverse equivalences and mod-two quaternionic and Cayley projective planes}\label{sec:reverse-equiv}

The comparison in Sections~\ref{sec:based-ops}--\ref{sec:equiv-transfer} works equally well with a mod-two homology equivalence $f : P \to M$ in the reverse direction. Indeed, if $H^*(M; k) \cong H^*(P; k)$ is concentrated in even degrees (as holds for all projective spaces and even-dimensional spheres), the universal coefficient theorem excludes all $2$-primary torsion in $H_*(M; \Z)$, so $H_i(M; \Z_{(2)})$ is free of rank $b_i(M; k)$ and therefore $b_i(M; \Q) = b_i(M; k) = b_i(P; k) = b_i(P; \Q)$ for every $i$; for an odd-dimensional sphere $P = S^n$ ($n$ odd), $b_i(M; \Q) \le b_i(M; k) = 0$ for $0 < i < n$ and $b_0 = b_n = 1$ give the same equality $b_i(M; \Q) = b_i(P; \Q)$. Because $\deg f$ is odd (hence nonzero), Poincar\'e duality makes $f^* : H^*(M; \Q) \to H^*(P; \Q)$ injective between spaces of equal finite dimension, hence a rational isomorphism as well. Clivio's naturality formula~\cite[Proposition~2.12 and Corollary~4.5, p.~23]{Cli25} applies equally with the simply connected target $M$, and inverting the resulting isomorphisms on based and equivariant cohomology transfers the exact same data to $M$, yielding infinitely many geometrically distinct prime closed $F$-geodesics on $M$.

We now realize such a reverse equivalence for every simply connected mod-two cohomology quaternionic or Cayley projective plane.

\begin{proposition}[Mod-two cohomology $\HP^2$ and $\OP^2$]\label{prop:hp2-op2}
Let $M$ be a closed simply connected smooth manifold with $H^*(M; \F_2) \cong \F_2[u]/(u^3)$ where $|u| = d \in \{4, 8\}$, and set $P := \HP^2$ (for $d = 4$) or $P := \OP^2$ (for $d = 8$). Then there exists a smooth mod-two homology equivalence $f : P \to M$.
\end{proposition}

\begin{proof}
Write $P = S^d \cup_{\varphi_d} e^{2d}$ where the Hopf attaching map $\varphi_d : S^{2d-1} \to S^d$ has Hopf invariant $H(\varphi_d) = 1$. Since $H^*(M; \F_2)$ is concentrated in degrees $0, d, 2d$, the localized integral homology $H_*(M; \Z_{(2)})$ is free of rank one in degrees $0, d, 2d$ and zero elsewhere. Apply the mod-$\Cc$ Hurewicz theorem for the acyclic Serre ideal $\Cc$ of all torsion abelian groups whose elements have odd order (equivalently, all abelian groups $A$ satisfying $A \otimes \Z_{(2)} = 0$)~\cite[Example~30.4 and Theorems~30.9, 31.2, pp.~105, 108--109]{Mil20}, first absolutely and then relatively. Because $M$ is simply connected and $H_i(M; \Z) \in \Cc$ for $0 < i < d$, there exists a map $a : S^d \to M$ inducing an isomorphism on $H_d(-; \Z_{(2)})$. For the mapping cylinder pair $(M_a, S^d)$, both spaces are simply connected ($d \ge 4$) and $H_i(M_a, S^d; \Z_{(2)}) = 0$ for all $i < 2d$ while $H_{2d}(M_a, S^d; \Z_{(2)}) \cong \Z_{(2)}$. By the relative mod-$\Cc$ Hurewicz theorem, there exists a relative map $(D^{2d}, S^{2d-1}) \to (M_a, S^d)$ hitting an odd multiple of the generator of $H_{2d}(M_a, S^d; \Z_{(2)})$. Its boundary $\alpha : S^{2d-1} \to S^d$ satisfies $a \circ \alpha \simeq *$, so $a$ extends to a map $S^d \cup_\alpha e^{2d} \to M$ inducing an isomorphism on $H_*(-; \F_2)$. Because $u^2 \neq 0$ in $H^{2d}(M; \F_2)$, the cup square in $S^d \cup_\alpha e^{2d}$ is nontrivial modulo two, so the Hopf invariant $h_0 := H(\alpha)$ is odd.

Recall~\cite[Proposition~4B.1 and Section~4.J, pp.~428, 473--474]{Hat02} that the suspension homomorphism $E : \pi_{2d-1}(S^d) \to \pi_{2d}(S^{d+1})$ surjects onto a cyclic group of order $24$ (for $d = 4$) or $240$ (for $d = 8$), and its kernel is the infinite cyclic subgroup generated by the Whitehead square $[\iota_d, \iota_d]$, which has Hopf invariant $\pm 2$. Hence $(E, H) : \pi_{2d-1}(S^d) \to \pi_{2d}(S^{d+1}) \times \Z$ is injective, and $H \bmod 2$ descends to a nontrivial homomorphism $\pi_{2d}(S^{d+1}) \to \Z/2$ sending both $E\varphi_d$ and $E\alpha$ to $1$. The projections of $E\alpha$ and $E\varphi_d$ onto the $2$-primary cyclic summand of $\pi_{2d}(S^{d+1})$ therefore each generate that summand. Choose an odd integer $L$ such that $L E\alpha = E\varphi_d$ on the $2$-primary summand and $L$ is divisible by the order of the odd-primary summand ($3$ for $d = 4$, $15$ for $d = 8$). Set $l := h_0 L$ and $t := h_0 L^2$ (both odd), and let $[l] : S^d \to S^d$ have degree $l$. Because $E\varphi_d$ is a suspension, left composition with $E([l])$ is multiplication by $l$, and comparing cup squares in mapping cones gives $H([l] \circ \varphi_d) = l^2 H(\varphi_d) = l^2$. Thus
\[
E([l] \circ \varphi_d) = l E\varphi_d = t E\alpha, \qquad H([l] \circ \varphi_d) = l^2 = t H(\alpha),
\]
since both $l E\varphi_d$ and $t E\alpha$ vanish on the odd-primary summand and agree as $h_0 L^2 E\alpha$ on the $2$-primary summand. Injectivity of $(E, H)$ yields $[l] \circ \varphi_d = t \alpha$ in $\pi_{2d-1}(S^d)$. Therefore $a \circ [l] \circ \varphi_d = t (a \circ \alpha) \simeq *$ in $\pi_{2d-1}(M)$, so $a \circ [l]$ extends over the $2d$-cell of $P = S^d \cup_{\varphi_d} e^{2d}$ to a continuous map $f : P \to M$. Since $l$ is odd, $f^*$ is an isomorphism on $H^d(-; \F_2)$ and hence also on the top cup square $H^{2d}(-; \F_2)$. Smooth approximation yields the desired mod-two homology equivalence.
\end{proof}

\section{Finite Covers and Complete Resolution Through Dimension Seven}\label{sec:dim7}

\subsection{Descent of reversible geodesic images under finite coverings}\label{sec:cover-descent}

\begin{proposition}[Finite-cover descent]\label{prop:cover-descent}
Let $\pi : \widetilde{N} \to N$ be a smooth covering of finite degree $s < \infty$ of a closed smooth manifold $N$, and let $\widetilde{F} := \pi^* F$ be the pullback of a smooth strongly convex reversible Finsler metric $F$ on $N$. If $(\widetilde{N}, \widetilde{F})$ carries infinitely many geometrically distinct prime closed geodesics, then so does $(N, F)$.
\end{proposition}

\begin{proof}
Every prime closed $\widetilde{F}$-geodesic $\tilde\gamma$ projects under $\pi$ to a closed $F$-geodesic $\pi \circ \tilde\gamma$ (possibly an iterate of a prime closed $F$-geodesic $c$). We claim that on any smooth strongly convex reversible Finsler manifold, two unit-$F$-speed prime closed geodesics $\gamma_1, \gamma_2 : \R \to X$ with the same geometric image agree up to parameter translation and reversal. Indeed, cover a compact fundamental period of $\gamma_1$ by finitely many compact embedded subarcs of $\gamma_1(\R)$. By the Baire category theorem, the preimage under $\gamma_2$ of one such embedded arc contains a nonempty open interval $I$. On $I$, $\gamma_2$ traces a smooth embedded arc of $\gamma_1$ with unit $F$-speed, so at any point $t_0 \in I$ the tangent lines of $\gamma_1$ and $\gamma_2$ coincide. Unit $F$-speed and reversibility $F(x, -v) = F(x, v)$ force $\dot\gamma_2(t_0) = \pm \dot\gamma_1(s_0)$, and uniqueness of solutions to the smooth geodesic spray on $TX \setminus 0$ yields $\gamma_2(t) = \gamma_1(s_0 \pm (t - t_0))$ for all $t \in \R$. Because the periods of any nonconstant periodic geodesic form a discrete closed subgroup of $\R$, a least positive period exists.

Consequently, for any fixed unit-speed prime closed $F$-geodesic $c : \R \to N$, every prime closed $\widetilde{F}$-geodesic $\tilde\gamma$ whose projection has image $c(\R)$ agrees up to parameter translation and reversal with the unique lift of $c$ starting at one of the $s$ points of $\pi^{-1}(c(0))$. Hence at most $s$ distinct geometric images upstairs project to the same geometric image $c(\R)$ downstairs, without any orientability or regularity hypothesis on $\pi$. Infinitude therefore descends from $\widetilde{N}$ to $N$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:1}]
Combine Sections~\ref{sec:equiv-transfer}--\ref{sec:reverse-equiv}, Proposition~\ref{prop:hp2-op2}, and Proposition~\ref{prop:cover-descent}. For a closed smooth manifold homotopy equivalent to $\RP^n$ ($n \ge 2$), the homotopy lifting property lifts the homotopy equivalence to a homotopy equivalence between the universal covers, which is covered by Section~\ref{sec:realize-maps}(1) and Proposition~\ref{prop:cover-descent}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:2}\textnormal{(2)} (All closed three-manifolds)]
Let $N$ be a closed smooth three-manifold with a smooth strongly convex reversible Finsler metric $F$. If $\pi_1(N)$ is infinite, Rademacher and Taimanov~\cite[Theorem~2 and Sections~3 and~6]{RT18} prove that $(N, F)$ admits infinitely many geometrically distinct prime closed geodesics (indeed with $\liminf_{t \to \infty} N(t)\log(t)/t > 0$). If $\pi_1(N)$ is finite, Perelman's elliptization theorem~\cite{Per02,Per03} identifies the compact simply connected universal cover $\widetilde{N}$ with $S^3$, so Theorem~\ref{thm:1} (or~\cite[Theorem~1]{Kit26} combined with Proposition~\ref{prop:cover-descent}) yields infinitely many geometrically distinct prime closed geodesics on $(N, F)$.
\end{proof}

\subsection{Detecting free loop homology in characteristic two}\label{sec:cobar-trace}

To prove Theorem~\ref{thm:2}(1), pass to the compact simply connected universal cover $M = \widetilde{N}$ of dimension $2 \le n \le 7$; by Proposition~\ref{prop:cover-descent}, it suffices to produce infinitely many geometrically distinct prime closed geodesics on $(M, \widetilde{F})$ (Figure~\ref{fig:dim7-spectral}). We will prove that either Section~\ref{sec:transfer} applies directly to $M$, or else the Betti numbers $b_i(\Lambda M; \K)$ are unbounded for $\K = \Q$ or $\K = k = \F_2$. In the latter case, the Finsler Gromoll--Meyer theorem due to Matthias~\cite{Mat80} and Rademacher~\cite[Theorem~7.6, p.~74]{Rad92} (stated for $\Q$ and prime fields, which suffices here) yields infinitely many geometrically distinct prime closed geodesics on $(M, \widetilde{F})$.

By Vigu\'e-Poirrier and Sullivan~\cite{VPS76}, we may assume that $H^*(M; \Q)$ is generated as an algebra by a single element. In odd dimensions, graded commutativity and Poincar\'e duality force $M$ to be a rational homology sphere. Throughout Sections~\ref{sec:cobar-trace}--\ref{sec:dim7-last}, write $k = \F_2$, $[x, y] := xy + yx$ for commutators in characteristic two, and $b_i := \dim_k H_i(M; k)$.

\begin{figure}[t!]
\centering
\resizebox{\textwidth}{!}{%
\begin{tikzpicture}[font=\scriptsize, >=Latex]
\begin{scope}[yshift=7.45cm]
  \node[anchor=west, font=\footnotesize\bfseries] at (0, 5.65) {(a) Exhaustive case routing for simply connected $M^n$ ($2 \le n \le 7$, monogenic $H^*(M;\Q)$)};

  \node[draw=archNavy, fill=archNavy!10, rounded corners=3pt, align=center, text width=16.0cm, inner sep=4pt, font=\scriptsize\bfseries] (root) at (8.2, 4.86)
    {Compact Simply Connected Universal Cover $M^n = \widetilde{N}$ ($2 \le n \le 7$, monogenic $H^*(M;\Q)$)\\[-1pt]{\tiny (if $H^*(M;\Q)$ is non-monogenic $\Rightarrow$ Vigu\'e-Poirrier--Sullivan~\cite{VPS76} + Finsler Gromoll--Meyer~\cite{Mat80,Rad92} directly)}};

  \node[draw=spNew, fill=spPrior!32, rounded corners=3pt, align=left, text width=3.70cm, minimum height=2.50cm, inner sep=5pt, font=\tiny] (c1) at (1.98, 2.62)
    {\raggedright\textbf{1. Mod-2 CROSS (Thm.~\ref*{thm:1})}\\[3pt]
     $\bullet\ n \in \{2,3\}$: mod-2 $S^n$\\[2pt]
     $\bullet\ n = 4$: mod-2 $S^4$ or $\CP^2$\\[2pt]
     $\bullet\ n \in \{5,6,7\}$: mod-2 $S^n$, $\CP^3$};

  \node[draw=collarBlue, fill=collarBlue!12, rounded corners=3pt, align=left, text width=3.70cm, minimum height=2.50cm, inner sep=5pt, font=\tiny] (c2) at (6.13, 2.62)
    {\raggedright\textbf{2. Poly.\ Proj.\ (Lem.~\ref*{lem:trace-tests}(1))}\\[3pt]
     $\bullet\ n = 5$: $r = b_2 \ge 2$\\[2pt]
     $\bullet\ n = 6$: $b_3 \ge 2$ (Wu $v_3=0$)\\[2pt]
     $\bullet\ n = 7$: $s \ge 2$, or $s=1,\, \partial c=0$};

  \node[draw=weakAmber!80!black, fill=weakAmber!22, rounded corners=3pt, align=left, text width=3.70cm, minimum height=2.50cm, inner sep=5pt, font=\tiny] (c3) at (10.27, 2.62)
    {\raggedright\textbf{3. $2\times 2$ Trace (Lem.~\ref*{lem:trace-tests}(2))}\\[3pt]
     $\bullet\ n = 5$: $r=1$ ($\partial t=[a,z]+\lambda a^3$)\\[2pt]
     $\bullet\ n = 6$: $b_3=0,\, b_2=1,\, u^2=0$\\[2pt]
     $\varrho(a)=x,\ \varrho(z)=y+x^q\frac{d}{dx}$};

  \node[draw=hardNew, fill=hardNew!12, rounded corners=3pt, align=left, text width=3.76cm, minimum height=2.50cm, inner sep=5pt, font=\tiny] (c4) at (14.42, 2.62)
    {\raggedright\textbf{4. Dim-7 Last Case (Sec.~\ref*{sec:dim7-last})}\\[3pt]
     $\bullet\ n = 7$: $s=r=1,\ \partial c=a^2$\\[2pt]
     $H^*(M;\F_2) \cong \F_2[u,v]/(u^3, v^2)$\\[2pt]
     Cobar $E_2$-collapse + CJY $\downarrow$};

  \node[draw=spNew, fill=spPrior!42, line width=1.1pt, rounded corners=3pt, align=center, text width=16.0cm, inner sep=4pt, font=\scriptsize\bfseries, text=spText] (foot) at (8.2, 0.38)
    {Infinitely Many Prime Closed Geodesics on $(M, \widetilde{F})$ $\xrightarrow{\text{Prop.~\ref*{prop:cover-descent} finite-cover descent}}$ $(N, F)$\\[-1pt]{\tiny (Columns 2--4 establish unbounded $b_*(\Lambda M; \F_2)$ $\Rightarrow$ Finsler Gromoll--Meyer theorem~\cite{Mat80,Rad92})}};

  \foreach \nd in {c1, c2, c3, c4}{
    \draw[->, archNavy, line width=0.85pt] (root.south -| \nd.north) -- (\nd.north);
    \draw[->, spNew, line width=0.85pt] (\nd.south) -- (foot.north -| \nd.south);
  }
\end{scope}

\begin{scope}[yshift=0cm]
  \node[anchor=west, font=\footnotesize\bfseries] at (0, 6.45) {(b) Dim-7 CJY spectral sequence $E_2^{p,q} = H^{-p}(M;\F_2) \otimes H_q(\Omega M;\F_2) \Rightarrow H_{p+q+7}(\Lambda M;\F_2)$};

  \node[draw=spNew!70, fill=spPrior!12, rounded corners=3pt, align=left, text width=5.65cm, inner sep=5pt, font=\scriptsize] at (3.0, 3.22)
    {\textbf{Step 1: Cobar $E_2$-Collapse (Sec.~\ref*{sec:dim7-last})}\\[2pt]
     $E_2 \cong \bigwedge(\alpha) \otimes \F_2[\beta, \zeta]$, $|\alpha|=(1,1)$, $|\beta|=(1,2)$, $|\zeta|=(2,4)$.\\
     Every monomial lies on the line $p = \lceil j/2 \rceil$, killing all $d_r$ ($r \ge 2$) and forcing strict commutativity of $H_*(\Omega M;\F_2)$ with $\F_2[\tilde\beta, \tilde\zeta] \subset H_*(\Omega M;\F_2)$.\\[6pt]
     \textbf{Step 2: Five Char-2 Squarings~\cite{CJY04,JM16}}\\[2pt]
     In column $p = 0$, $d_r(x^2) = x d_r(x) + d_r(x) x = 0$ on pages $r = 2, 3, 4, 5, 7$ (and $d_6 \equiv 0$ since $H^6(M;\F_2) = 0$).\\
     Thus $\F_2[\tilde\beta^{32}, \tilde\zeta^{32}] \subset E_\infty^{0,*}$, giving\\[3pt]
     $\displaystyle\dim_{\F_2} H_{128m+7}(\Lambda M;\F_2) \ge m + 1\ (m \ge 0).$};

  \begin{scope}[xshift=6.5cm]
    \fill[spPrior!20] (7.25, 0.85) rectangle (8.35, 5.75);
    \fill[black!7] (1.65, 0.85) rectangle (2.55, 5.75);

    \draw[->, black!75, line width=0.9pt] (0.55, 0.85) -- (8.85, 0.85) node[right, font=\scriptsize] {$p$};
    \draw[->, black!75, line width=0.9pt] (7.80, 0.65) -- (7.80, 5.95) node[right, font=\scriptsize] {$q$};

    \foreach \p/\x/\hlab in {-7/1.20/u^2v, -6/2.10/0, -5/3.00/uv, -4/3.90/u^2, -3/4.80/v, -2/5.70/u, -1/6.60/0, 0/7.80/1}{
      \draw[black!20, densely dotted] (\x, 0.85) -- (\x, 5.75);
      \node[font=\scriptsize] at (\x, 0.60) {$\p$};
      \node[font=\tiny, text=archSlate] at (\x, 0.26) {$\hlab$};
    }
    \node[font=\tiny\bfseries, text=archSlate] at (0.35, 0.26) {$H^{-p}$:};

    \node[font=\tiny\bfseries, text=archSlate, rotate=90] at (2.10, 3.10) {$H^6(M;\F_2)=0$ ($d_6\equiv 0$)};
    \node[anchor=east, font=\tiny\bfseries, text=spText, align=right] at (7.15, 5.65) {Permanent column\\[-1pt](zero incoming boundaries)};

    \foreach \y/\lbl in {1.25/{q=2,4}, 2.01/{(\cdot)^2}, 2.77/{(\cdot)^4}, 3.53/{(\cdot)^8}, 4.29/{(\cdot)^{16}}, 5.05/{E_\infty^{0,64/128}}}{
      \fill[spNew] (7.80, \y) circle (2.3pt);
      \node[anchor=west, font=\tiny, text=spText] at (7.94, \y) {$\lbl$};
    }

    \draw[->, hardNew, line width=0.9pt, densely dashed] (7.72, 1.28) -- (5.76, 1.72) node[pos=0.52, above=1.8pt, sloped, font=\tiny, fill=white, inner sep=0.6pt] {$d_2(x^2)=0$};
    \draw[->, hardNew, line width=0.9pt, densely dashed] (7.72, 2.04) -- (4.86, 2.58) node[pos=0.52, above=1.8pt, sloped, font=\tiny, fill=white, inner sep=0.6pt] {$d_3(x^2)=0$};
    \draw[->, hardNew, line width=0.9pt, densely dashed] (7.72, 2.80) -- (3.96, 3.42) node[pos=0.52, above=1.8pt, sloped, font=\tiny, fill=white, inner sep=0.6pt] {$d_4(x^2)=0$};
    \draw[->, hardNew, line width=0.9pt, densely dashed] (7.72, 3.56) -- (3.06, 4.24) node[pos=0.52, above=1.8pt, sloped, font=\tiny, fill=white, inner sep=0.6pt] {$d_5(x^2)=0$};
    \draw[->, hardNew, line width=0.9pt, densely dashed] (7.72, 4.32) -- (1.26, 5.14) node[pos=0.55, above=1.8pt, sloped, font=\tiny, fill=white, inner sep=0.6pt] {$d_7(x^2)=0$};
  \end{scope}
\end{scope}
\end{tikzpicture}}
\caption{\textbf{Complete classification of finite-$\pi_1$ closed manifolds through dimension seven and the dimension-seven spectral-sequence mechanism (Section~\ref{sec:dim7}).} \textbf{(a)}~Every compact simply connected universal cover $M^n$ ($2 \le n \le 7$) with monogenic rational cohomology falls into one of four mutually exhaustive branches: mod-two CROSS transfer (Theorem~\ref{thm:1}), polynomial cobar projection (Lemma~\ref{lem:trace-tests}(1)), rank-two differential-operator Hochschild trace over $\F_2[x^2, y]$ (Lemma~\ref{lem:trace-tests}(2)), or the final dimension-seven algebra $\F_2[u,v]/(u^3,v^2)$ (Section~\ref{sec:dim7-last}). \textbf{(b)}~In the final dimension-seven case, the cobar spectral sequence collapses at $E_2$ along the line $p = \lceil j/2 \rceil$, forcing commutativity of $H_*(\Omega M; \F_2)$; in the second-quadrant Cohen--Jones--Yan spectral sequence~\cite{CJY04,JM16}, $H^6(M; \F_2) = 0$ kills $d_6$ and five characteristic-two squarings ($r = 2, 3, 4, 5, 7$) map $\tilde\beta, \tilde\zeta$ to permanent cycles $\tilde\beta^{32} \in E_\infty^{0, 64}$ and $\tilde\zeta^{32} \in E_\infty^{0, 128}$, yielding $\dim_{\F_2} H_{128m+7}(\Lambda M; \F_2) \ge m + 1$.}\label{fig:dim7-spectral}
\end{figure}

\begin{proposition}[Minimal cobar chain model without formality]\label{prop:cobar}
Let $M$ be a closed simply connected manifold, and let $A = T(V_H)$ be the free tensor algebra over $k = \F_2$ on a graded vector space $V_H$ with homogeneous generators of degree $j - 1$ indexed by a basis of $\widetilde{H}_j(M; k)$. There exists a differential $\partial$ of degree $-1$ on $A$ with no linear part ($\partial(V_H) \subset T^{\ge 2}(V_H)$), whose quadratic part is dual to the cup product on $\widetilde{H}^*(M; k)$ in the dual basis, such that
\[
\HH_*(A, \partial) \cong H_*(\Lambda M; k)
\]
in total homological degree.
\end{proposition}

\begin{proof}
Begin with Adams' reduced cobar construction $\Omega C_*(M) = (T(V), D)$ on the normalized chains of a $1$-reduced simplicial model of $M$ over $k$~\cite[Section~3]{MMR21}. Its differential splits as $D = D_1 + D_2$, where $D_1$ is the internal chain boundary (preserving word length) and $D_2$ is the reduced Alexander--Whitney diagonal (increasing word length by one). Choose a vector-space decomposition $V = V_H \oplus U' \oplus D_1 U'$ where $V_H$ consists of homogeneous cycle representatives of $H(V, D_1) \cong s^{-1} \widetilde{H}_*(M; k)$ and $D_1$ is injective on $U'$. Replacing each basis element $D_1 u$ ($u \in U'$) by $Du = D_1 u + D_2 u$ is an invertible degree-wise triangular change of algebra generators on $T(V)$, because every generator of $V$ has positive degree and $D_2 u$ is a sum of words in letters of strictly lower degree. Equivalently, there is a unique recursively defined algebra retraction $r : T(V) \to T(V_H)$ with $r|_{V_H} = \id$, $r(U') = 0$, and $r(D_1 u) = r(D_2 u)$, satisfying $r(V) \subset T^{\ge 1}(V_H)$ and therefore preserving the decreasing word-length filtration; its kernel is the two-sided differential ideal $I \subset T(V)$ generated by $U'$ and $D U'$, yielding $A := T(V)/I \cong T(V_H)$ with the induced differential $\partial$. Filtering both $T(V)$ and $A$ by word length (which is finite in every total degree since all generators have positive degree), the induced map on the first homology page is the isomorphism $T(H(V, D_1)) \xrightarrow{\sim} T(V_H)$ by the K\"unneth theorem over $k$. Hence the quotient map $(T(V), D) \to (A, \partial)$ is a quasi-isomorphism of differential graded algebras. On $V_H$, $D_1$ vanishes and the projection of $D_2$ to $V_H \otimes V_H$ is dual to the cup product on $\widetilde{H}^*(M; k)$. Filtering the Hochschild chain complex by bar length and applying the K\"unneth theorem over the field $k$ shows that DGA quasi-isomorphisms preserve Hochschild homology. Finally, working with the strictly associative Moore loop monoid $\Omega^{\mathrm{M}} M$, Adams' DGA quasi-isomorphism $\Omega C_*(M) \xrightarrow{\sim} C_*^{\square}(\Omega^{\mathrm{M}} M; k)$ to normalized cubical chains~\cite[Section~3]{MMR21}, the standard shuffle triangulation of cubes giving a multiplicative quasi-isomorphism from normalized cubical chains to normalized simplicial singular chains $C_*(\Omega^{\mathrm{M}} M; k)$ (since the triangulation of a product of cubes is the shuffle product), and the Burghelea--Fiedorowicz--Goodwillie theorem (see Menichi~\cite[Theorem~3.1]{Men01}) identify $\HH_*(A, \partial) \cong H_*(\Lambda M; k)$, and strong $H^1$ loops compute the same homology as continuous loops by Section~\ref{sec:based-ops}.
\end{proof}

\begin{lemma}[Polynomial and rank-two differential-operator Hochschild trace tests]\label{lem:trace-tests}
Let $(A, \partial)$ be the minimal cobar model of Proposition~\ref{prop:cobar} over $k = \F_2$.
\begin{enumerate}
\item \textnormal{(Polynomial projection test)} If there is a graded (or ungraded) $k$-algebra homomorphism $\varphi : A \to R$ into a commutative $k$-algebra $R$ with $\varphi(\partial A) = 0$ that sends two $\partial$-cycle generators $x_1, x_2$ of positive degrees $h_1, h_2$ to algebraically independent elements of $R$, then $\dim_k H_{m h_1 h_2}(\Lambda M; k) \ge m + 1$ for every $m \ge 0$.
\item \textnormal{(Rank-two trace test)} Suppose $A$ is generated by $\partial$-cycles $a, z$ of degrees $1$ and $q - 1$ (with $q \in \{3, 4\}$) and a single top generator $t$ of degree $q + 1$ with
\[
\partial t = [a, z] + \lambda a^q, \qquad \lambda \in k.
\]
Then $\dim_k H_{2m}(\Lambda M; k)$ is unbounded as $m \to \infty$.
\end{enumerate}
\end{lemma}

\begin{proof}
Any word $w \in A_d$ with $\partial w = 0$ is a cycle in bar length zero of the Hochschild chain complex of $(A, \partial)$. Any $k$-linear map $\vartheta : A \to Z$ vanishing on $\partial A$ and on all commutators $[A, A]$, extended by zero on positive bar lengths, vanishes on all Hochschild boundaries (since only the internal differential from bar length zero and the commutator boundary from bar length one land in bar length zero) and therefore descends to $\HH_*(A, \partial) \cong H_*(\Lambda M; k)$.

For~(1), $\varphi$ itself vanishes on $\partial A$ and $[A, A]$; for each $m \ge 0$, the $m + 1$ cycle words $x_1^{r h_2} x_2^{(m - r) h_1}$ ($0 \le r \le m$) all have total degree $m h_1 h_2$ and map to linearly independent monomials in $R$.

For~(2), if $\lambda = 0$, part~(1) applies immediately. Assume $\lambda = 1$, set $B := k[x^2, y]$, and regard $k[x, y]$ as a free rank-two $B$-module with basis $\{1, x\}$. Define a $k$-algebra homomorphism $\varrho : A \to \End_B(k[x, y])$ by
\[
\varrho(a) := \text{multiplication by } x, \qquad \varrho(z) := y + x^q \frac{d}{dx}, \qquad \varrho(t) := 0.
\]
In characteristic two, $\frac{d}{dx}$ is $B$-linear (since $\frac{d}{dx}(x^2) = 0$), and the Leibniz rule gives $[\varrho(a), \varrho(z)](f) = x(x^q f') + x^q(x f)' = x^q f$, so $[\varrho(a), \varrho(z)] + \varrho(a)^q = 0$. Hence $\varrho(\partial A) = 0$. Composing $\varrho$ with the ordinary $2 \times 2$ matrix trace $\tr_B : \End_B(k[x, y]) \to B$ kills both $\partial A$ and $[A, A]$.

We compute $\tr_B(\varrho(a^i z^j))$ for any odd integer $j \ge 1$ and any $i \ge 0$ with $i + q$ odd. Expanding $\varrho(z)^j = (y + x^q \frac{d}{dx})^j$ and left-multiplying by $\varrho(a)^i$ (multiplication by $x^i$), the $y^j$ term in $\varrho(a^i z^j)$ is $y^j \varrho(a)^i$, whose trace vanishes because multiplication by $x^i$ has trace zero in characteristic two ($x^i \cdot 1 = x^i$ and $x^i \cdot x = x^{i+1}$ have identical diagonal entries when $i$ is even, and zero diagonal entries when $i$ is odd). Because $j$ is odd and $y$ commutes with $x^q \frac{d}{dx}$, the coefficient of $y^{j-1}$ in $\varrho(a^i z^j)$ is $j x^{i+q} \frac{d}{dx} = x^{i+q} \frac{d}{dx}$. On the $B$-basis $\{1, x\}$, this operator sends $1 \mapsto 0$ and $x \mapsto x^{i+q} = (x^2)^{(i+q-1)/2} \cdot x$ (since $i + q$ is odd), so its trace is $(x^2)^{(i+q-1)/2} \neq 0$. Thus the leading term in $y$ of $\tr_B(\varrho(a^i z^j))$ is $y^{j-1} (x^2)^{(i+q-1)/2}$.

For any integer $m \ge 1$, set $d_0 := 2m$, let $j$ range over all odd integers with $1 \le j \le d_0/(q - 1)$, and set $i := d_0 - (q - 1) j \ge 0$. Then $i + q = d_0 + j + q(1 - j) \equiv 0 + 1 + 0 = 1 \pmod{2}$ (for both $q = 3$ and $q = 4$), and every word $a^i z^j$ is a $\partial$-cycle of total degree $2m$. Their traces have pairwise distinct leading $y$-degrees $j - 1$, hence are linearly independent over $k$, proving $\dim_k H_{2m}(\Lambda M; k) \ge \lfloor (2m/(q-1) + 1)/2 \rfloor \to \infty$.
\end{proof}

\subsection{Dimensions two through six}\label{sec:dim2-6}

Let $M$ be a closed simply connected manifold of dimension $2 \le n \le 6$ with monogenic rational cohomology.
\begin{itemize}
\item \textbf{Dimensions $n = 2, 3$:} Simple connectivity and Poincar\'e duality make $M$ a mod-two homology sphere, handled by Theorem~\ref{thm:1}.
\item \textbf{Dimension $n = 4$:} By simple connectivity and Poincar\'e duality, $H^3(M; \Z) \cong H_1(M; \Z) = 0$, so by universal coefficients $H_2(M; \Z)$ is free abelian. Hence $b_2 = b_2(M; \Q) \le 1$. If $b_2 = 0$, $M$ is a mod-two homology sphere; if $b_2 = 1$, nondegeneracy of the mod-two intersection pairing forces $x^2 \neq 0$ for the generator $x \in H^2(M; k)$, so $H^*(M; k) \cong H^*(\CP^2; k)$. Both cases are covered by Theorem~\ref{thm:1}.
\item \textbf{Dimension $n = 5$:} $M$ is a rational homology sphere, and simple connectivity with Poincar\'e duality gives $b_1 = b_4 = 0$ and $b_2 = b_3 =: r$. If $r = 0$, $M$ is a mod-two homology sphere (Theorem~\ref{thm:1}). If $r \ge 2$, the minimal cobar model $A$ has no generators in degree three (since $b_4 = 0$) and at least two degree-two generators (from $H_3(M; k)$), which are automatically $\partial$-cycles because $\partial$ is decomposable and all generators have degree at least one. Projecting two degree-two generators to independent polynomial variables and killing all other generators kills the degree-four top generator's differential (which has odd degree three and therefore cannot be formed from degree-two letters), so Lemma~\ref{lem:trace-tests}(1) gives unbounded Betti numbers. If $r = 1$, the generators of $A$ have degrees $1, 2, 4$ (from $H_2, H_3, H_5$); the first two are $\partial$-cycles, and by Poincar\'e duality $H^2 \times H^3 \to H^5$ and degree counting, the top differential has the form $[a, z] + \lambda a^3$, so Lemma~\ref{lem:trace-tests}(2) with $q = 3$ applies.
\item \textbf{Dimension $n = 6$:} By simple connectivity and Poincar\'e duality, $b_1 = b_5 = 0$. On any closed oriented $6$-manifold, $w_1 = 0$ implies Wu classes $v_1 = 0$ and $v_2 = w_2$, and the Wu relation $w_3 = v_3 + \Sq^1(v_2) + \Sq^2(v_1)$ combined with the Stiefel--Whitney Wu formula $\Sq^1(w_2) = w_1 w_2 + w_3 = w_3$ yields $v_3 = 0$. Therefore $\langle x^2, [M] \rangle = \langle \Sq^3(x), [M] \rangle = \langle v_3 \cup x, [M] \rangle = 0$ for all $x \in H^3(M; k)$, so the nondegenerate mod-two cup pairing on $H^3(M; k)$ is alternating and $b_3$ is even.
\begin{itemize}
\item If $b_3 \ge 2$, send two degree-two generators (from $H_3(M; k)$, dual to classes $x_1, x_2 \in H^3(M; k)$) to independent commuting polynomial variables $X, Y \in k[X, Y]$ and kill all other generators. Because $b_5 = 0$, there are no generators of degree four below the top, so every generator below the top has differential of degree at most two, which vanishes on degree-two letters since $\partial$ is decomposable. For the top generator (degree five, differential of degree four), the only surviving terms on the two chosen degree-two letters are the quadratic terms dual to the middle cup pairing: the coefficients of $X^2$ and $Y^2$ are $\langle x_1^2, [M] \rangle = \langle x_2^2, [M] \rangle = 0$ by $v_3 = 0$, while the coefficients of $XY$ and $YX$ are equal by graded commutativity of cup product in characteristic two, so $XY + YX = 0$ in $k[X, Y]$. Thus all differentials vanish under the projection, and Lemma~\ref{lem:trace-tests}(1) applies.
\item If $b_3 = 0$, universal coefficients in degree three exclude $2$-primary torsion in $H_2(M; \Z)$, so $b_2 = b_2(M; \Q) \le 1$. If $b_2 = 0$, $M$ is a mod-two homology sphere (Theorem~\ref{thm:1}). If $b_2 = 1$, let $u$ generate $H^2(M; k)$. If $u^2 \neq 0$, then Poincar\'e duality gives $u^3 \neq 0$, so $H^*(M; k) \cong H^*(\CP^3; k)$ (Theorem~\ref{thm:1}). If $u^2 = 0$, the generators of $A$ have degrees $1, 3, 5$ (from $H_2, H_4, H_6$); the degree-three generator $z$ is a $\partial$-cycle because the only decomposable word of degree two is $a^2$, which is dual to $u^2 = 0$. By Poincar\'e duality $H^2 \times H^4 \to H^6$, the top differential is $[a, z] + \lambda a^4$, and Lemma~\ref{lem:trace-tests}(2) with $q = 4$ applies.
\end{itemize}
\end{itemize}

\subsection{Dimension seven}\label{sec:dim7-last}

Let $M$ be a closed simply connected $7$-manifold with monogenic rational cohomology, hence a rational homology $7$-sphere. Set $r := b_2 = b_5$ and $s := b_3 = b_4$. Because $H_1(M; \Z) = 0$ and $H_2(M; \Z)$ is finite abelian, $r$ equals the number of cyclic $2$-primary summands of $H_2(M; \Z)$, and universal coefficients in degree three give $H_3(M; k) \cong (H_3(M; \Z) \otimes k) \oplus \Tor(H_2(M; \Z), k)$, whence $s \ge r$.

\begin{itemize}
\item \textbf{Case $s = 0$:} Then $r = 0$, so $M$ is a mod-two homology $7$-sphere (Theorem~\ref{thm:1}).
\item \textbf{Case $s \ge 2$:} Map two degree-two generators of $A$ (from $H_3(M; k)$) to independent commuting polynomial variables and kill all other generators. Every generator below the top has differential of degree at most three (and $\partial$ is decomposable, so any word of length at least two in degree-two letters has degree at least four), while the top generator has differential of odd degree five (impossible to build from even-degree letters). Lemma~\ref{lem:trace-tests}(1) therefore gives unbounded free-loop Betti numbers.
\item \textbf{Case $s = 1$ and $\partial c = 0$:} Let $b, c$ be the generators of degrees $2$ and $3$ (from $H_3, H_4$), and let $a, d$ be the generators of degrees $1$ and $4$ if $r = 1$. Since $\partial$ is decomposable, $\partial b = 0$, and by assumption $\partial c = 0$. Project $b, c$ to independent commuting polynomial variables and kill all other generators. If $r = 1$, $\partial d$ has degree three, which cannot be formed as a decomposable word in $\{b, c\}$ (minimum decomposable degree four); the top differential has degree five, whose only decomposable words in $\{b, c\}$ are $bc$ and $cb$, carrying equal coefficients $1$ by Poincar\'e duality $H^3 \times H^4 \to H^7$ and therefore canceling upon commuting in characteristic two. Lemma~\ref{lem:trace-tests}(1) applies.
\item \textbf{Case $s = 1$, $r = 1$, and $\partial c = a^2$:} Because $\partial c$ is dual to the cup square on $H^2(M; k)$, the generator $u \in H^2(M; k)$ satisfies $u^2 \neq 0$. If $v$ generates $H^3(M; k)$, Poincar\'e duality makes $u^2 v$ the generator of $H^7(M; k)$; since $b_1 = b_6 = 0$ and $b_2 = b_3 = b_4 = b_5 = 1$, we have $u^3 = 0$ and $v^2 = 0$ (both lying in $H^6(M; k) = 0$), so the mod-two cohomology ring is completely determined:
\[
H^*(M; k) \cong k[u, v]/(u^3, v^2), \qquad |u| = 2, \qquad |v| = 3.
\]
We now prove unboundedness of $b_*(\Lambda M; k)$ directly by two multiplicative spectral sequences (Figure~\ref{fig:dim7-spectral}(b)).

First, filter Adams' cobar algebra $\Omega C_*(M)$ by the decreasing word-length filtration $F^p = \bigoplus_{\ell \ge p} (s^{-1} \overline{C}_*(M))^{\otimes \ell}$. Writing bidegrees as (word length, total homological degree), the multiplicative cobar spectral sequence has $E_2$-page
\[
E_2 = \Ext_{H^*(M; k)}(k, k) \cong \bigwedge(\alpha) \otimes k[\beta, \zeta], \qquad |\alpha| = (1, 1), \quad |\beta| = (1, 2), \quad |\zeta| = (2, 4).
\]
Explicitly, for $k[u]/(u^3)$ the periodic free resolution alternating multiplication by $u$ and $u^2$ has degree-one class $\alpha$ (lifting by maps alternating multiplication by $1$ and $u$, so $\alpha^2 = 0$ on augmentation) and period-two polynomial generator $\zeta$ of internal degree $6$ and resolution length $2$ (total degree $6 - 2 = 4$); for $k[v]/(v^2)$, the periodic resolution multiplying by $v$ at every positive step yields the polynomial generator $\beta$ of internal degree $3$ and resolution length $1$ (total degree $3 - 1 = 2$). Tensoring the two resolutions over $k$ yields the stated $E_2$ algebra.

Every nonzero monomial $\alpha^\varepsilon \beta^a \zeta^b$ ($\varepsilon \in \{0, 1\}$, $a, b \ge 0$) has total degree $j = \varepsilon + 2a + 4b$ and word length $\varepsilon + a + 2b = \lceil j/2 \rceil$. Because a higher differential $d_r$ ($r \ge 2$) raises word length by $r$ and lowers total degree by $1$, and $\lceil (j - 1)/2 \rceil \le \lceil j/2 \rceil < \lceil j/2 \rceil + r$, every higher differential vanishes and the spectral sequence collapses at $E_2$. Moreover, in each total degree $j$, the induced filtration on $H_j(\Omega M; k)$ satisfies $F^{\lceil j/2 \rceil} H_j(\Omega M; k) = H_j(\Omega M; k)$ and $F^{\lceil j/2 \rceil + 1} H_j(\Omega M; k) = 0$. For any homogeneous elements $x \in H_i(\Omega M; k)$ and $y \in H_j(\Omega M; k)$, commutativity of $E_\infty = E_2$ forces the commutator $[x, y]$ to lie in filtration
\[
F^{\lceil i/2 \rceil + \lceil j/2 \rceil + 1} H_{i+j}(\Omega M; k) \subset F^{\lceil (i+j)/2 \rceil + 1} H_{i+j}(\Omega M; k) = 0.
\]
Thus the Pontryagin algebra $H_*(\Omega M; k)$ is strictly commutative, and any lifts $\tilde\beta \in H_2(\Omega M; k)$ and $\tilde\zeta \in H_4(\Omega M; k)$ of $\beta$ and $\zeta$ generate a polynomial subalgebra $k[\tilde\beta, \tilde\zeta] \subset H_*(\Omega M; k)$ (since their monomials have linearly independent leading terms in $E_\infty$).

Second, apply the multiplicative second-quadrant Cohen--Jones--Yan spectral sequence~\cite[Theorem~1]{CJY04} over $k = \F_2$ together with the characteristic-two squaring mechanism of Jones and McCleary~\cite[Lemma~2.3 and Theorem~2.1, pp.~2680--2681]{JM16}. With indexing $-7 \le p \le 0$ and $q \ge 0$, via the universal coefficient isomorphism over the field $k$ (since $M$ is simply connected and hence orientable, with finite-dimensional $H_q(\Omega M; k)$), it has
\[
E_2^{p, q} = H^{-p}(M; k) \otimes H_q(\Omega M; k) \;\Longrightarrow\; H_{p+q+7}(\Lambda M; k), \qquad d_r : E_r^{p, q} \longrightarrow E_r^{p-r, q+r-1},
\]
where each $E_r$ is an algebra and $d_r$ is a derivation. Because both $H^*(M; k)$ and $H_*(\Omega M; k)$ are commutative over $k$, $E_2$ is commutative, and by induction every page $E_r$ ($r \ge 2$) is commutative in characteristic two. Because $E_r^{p, q} = 0$ for $p > 0$, no differential can land in column $p = 0$. Following~\cite[Lemma~2.3]{JM16}, on each page $E_r$ ($r \ge 2$) the derivation rule in characteristic two gives $d_r(x^2) = x d_r(x) + d_r(x) x = 0$ for every element $x$ of column $p = 0$; moreover, $d_6$ vanishes automatically on column $p = 0$ because $H^6(M; k) = 0$. Thus squaring at the five pages $r = 2, 3, 4, 5, 7$ sends $\tilde\beta$ and $\tilde\zeta$ to permanent cycles $\tilde\beta^{32} \in E_\infty^{0, 64}$ and $\tilde\zeta^{32} \in E_\infty^{0, 128}$ (with no further differentials possible for $r \ge 8$ since $p - r \le -8$), and they remain algebraically independent because no boundaries enter column $p = 0$. Hence $k[\tilde\beta^{32}, \tilde\zeta^{32}] \subset E_\infty^{0, *}$. For every integer $m \ge 0$, the $m + 1$ monomials $(\tilde\beta^{32})^{2i} (\tilde\zeta^{32})^{m - i}$ ($0 \le i \le m$) are linearly independent in $E_\infty^{0, 128m}$, giving
\[
\dim_k H_{128m + 7}(\Lambda M; k) \ge m + 1 \qquad \text{for all } m \ge 0.
\]
(Note also that because $H_*(\Omega M; k)$ has quadratic polynomial growth while $H^*(M; k)$ is not monogenic, \cite[Theorems~1.1--1.2]{JM16} combined with~\cite[Theorem~7.6]{Rad92} likewise yield unboundedness.) This completes the proof of Theorem~\ref{thm:2}(1). \hfill$\square$
\end{itemize}

\section{Discussion}\label{sec:discussion}

Theorems~\ref{thm:1} and~\ref{thm:2} establish unrestricted reversible Finsler closed geodesic infinitude across all compact rank-one symmetric spaces, all homotopy equivalents, all mod-two cohomology spheres, complex projective spaces, and projective planes ($\HP^2$ and $\OP^2$), all finite quotients, and all finite-fundamental-group manifolds through dimension seven, right up to Katok's irreversibility boundary. Four natural questions remain open:

\begin{openquestion}[Higher-height mod-two cohomology $\HP^m$ ($m \ge 3$) and odd-primary rational models]\label{oq:hp-m}
Does every simply connected closed smooth manifold $M$ with $H^*(M; \F_2) \cong H^*(\HP^m; \F_2)$ for $m \ge 3$ (or sharing only the rational cohomology ring of a CROSS, with $2$-primary torsion or non-CROSS mod-two cohomology) admit a mod-two or odd-primary transfer establishing infinitely many prime closed geodesics for every smooth reversible Finsler metric?
\end{openquestion}

\begin{openquestion}[Finite fundamental groups in dimension $n \ge 8$]\label{oq:dim8}
In dimension $n = 8$, the remaining simply connected rationally monogenic manifolds beyond mod-two $S^8$, $\CP^4$, and $\HP^2$ include manifolds with $2$-primary torsion in $H_2$ or $H_3$ and more intricate mod-two cup structures. Does the minimal cobar, Hochschild trace, and characteristic-two squaring framework extend to prove unrestricted reversible Finsler closed geodesic infinitude for all closed finite-$\pi_1$ manifolds in dimension $8$ and higher?
\end{openquestion}

\begin{openquestion}[Infinite fundamental groups in dimension $n \ge 4$]\label{oq:inf-pi1}
While Theorem~\ref{thm:2}(2) settles all closed $3$-manifolds via~\cite{RT18} and Perelman's elliptization theorem~\cite{Per02,Per03}, does every closed smooth manifold of dimension $n \ge 4$ with infinite fundamental group (for instance, manifolds whose fundamental group has only finitely many conjugacy classes of nontrivial elements, or finitely generated torsion-free groups with bounded free-loop Betti numbers) carry infinitely many geometrically distinct prime closed geodesics for every smooth reversible Finsler metric?
\end{openquestion}

\begin{openquestion}[Quantitative growth of prime closed geodesics]\label{oq:counting}
Beyond qualitative infinitude, what universal lower bounds hold for the prime closed geodesic counting function $N_F(t)$ on reversible Finsler projective spaces, exotic spheres, and finite-$\pi_1$ manifolds through dimension seven?
\end{openquestion}

\appendix

\section{Self-Contained Five-Step Finsler Loop Shortening and Filling}\label{app:filling}

We record here the complete five-step proof of Proposition~\ref{prop:filling}, adapting~\cite[Section~4, pp.~15--20]{OAI345} to any smooth strongly convex reversible Finsler manifold $(M, F)$ while keeping endpoints fixed throughout so that the filling bound applies simultaneously to $\Omega_q M$ and $\Lambda M$.

\begin{lemma}[Continuous Finsler arclength homotopy]\label{lem:arclength}
There is a jointly continuous map $\Psi : [0, 1] \times H^1([0, 1], M) \to H^1([0, 1], M)$ in the strong $H^1$ topology such that $\Psi_0 = \id$, $\Psi_1 \gamma$ has constant $F$-speed almost everywhere, every $\Psi_u$ preserves Finsler length $\ell_F$ and endpoints, constant paths and constant-$F$-speed paths are fixed, and
\begin{equation}\label{eq:arclength-energy}
E_F(\Psi_u \gamma) \le (1 - u) E_F(\gamma) + u\, \ell_F(\gamma)^2 \le E_F(\gamma).
\end{equation}
Furthermore, $\Psi_u$ commutes with reversal $\gamma(t) \mapsto \gamma(1 - t)$, preserves $\Omega_q M$ and $\Lambda M$, preserves evaluation at zero, and fixes the constant-loop subspace.
\end{lemma}

\begin{proof}
Define $v(t) := F(\gamma(t), \dot\gamma(t))$ and $L := \ell_F(\gamma) = \int_0^1 v(t)\, dt$. For $L = 0$, leave the constant path fixed for all $u$. For $L > 0$, set $\sigma(t) := L^{-1} \int_0^t v(s)\, ds$ and $\phi_u(t) := (1 - u) t + u \sigma(t)$. Define $\Psi_u \gamma := \gamma \circ \phi_u^{-1}$ for $u < 1$, and define $\Psi_1 \gamma(s)$ to be the constant value of $\gamma$ on the interval fiber $\sigma^{-1}(s)$ (where $v = 0$ almost everywhere, hence $|\dot\gamma|_g = 0$ almost everywhere by~\eqref{eq:hessian-bounds}). Exactly as in~\cite[Lemma~4.1, pp.~15--16]{OAI345}, for $s_1 < s_2$ and $t_1 \in \sigma^{-1}(s_1)$, $t_2 \in \sigma^{-1}(s_2)$ we have $d_F(\Psi_1 \gamma(s_1), \Psi_1 \gamma(s_2)) \le \int_{t_1}^{t_2} v(t)\, dt = L(s_2 - s_1)$, so $\Psi_1 \gamma$ is $F$-Lipschitz with constant $L$, satisfies $\ell_F(\Psi_1 \gamma) = L$, has $F$-speed $L$ almost everywhere, and satisfies $E_F(\Psi_1 \gamma) = L^2$. For $u \in [0, 1)$, the change of variables $s = \phi_u(t)$, positive homogeneity of $F$, and convexity of $y \mapsto 1/y$ on $(0, \infty)$ give
\[
E_F(\Psi_u \gamma) = \int_0^1 \frac{v(t)^2}{(1 - u) + u v(t)/L}\, dt \le \int_0^1 \bigl((1 - u) v(t)^2 + u L v(t)\bigr)\, dt = (1 - u) E_F(\gamma) + u L^2,
\]
where the pointwise integrand inequality holds trivially where $v(t) = 0$. This proves~\eqref{eq:arclength-energy} for all $u \in [0, 1]$.

For joint strong $H^1$ continuity, let $\gamma_i \to \gamma$ strongly in $H^1$ and $u_i \to u$. In local coordinate charts covering $\gamma([0, 1])$, continuity of $F$ on $TM$ and the bound $F(x, v) \le \sqrt{\mu_+} |v|_g$ imply $v_i \to v$ in $L^2([0, 1])$ and hence $L_i \to L$. The argument of~\cite[Lemma~4.1, p.~16]{OAI345} then gives uniform convergence $\Psi_{u_i} \gamma_i \to \Psi_u \gamma$ and energy convergence $E_F(\Psi_{u_i} \gamma_i) \to E_F(\Psi_u \gamma)$ in all three cases ($L > 0, u < 1$; $L > 0, u = 1$; and $L = 0$). Corollary~\ref{cor:h1-conv} upgrades uniform and energy convergence to strong $H^1$ convergence $\Psi_{u_i} \gamma_i \to \Psi_u \gamma$. Finally, reversibility $F(x, -v) = F(x, v)$ implies that the arclength function of the reversed path $\bar\gamma(t) = \gamma(1 - t)$ is $1 - \sigma(1 - t)$, so $\Psi_u$ commutes with reversal.
\end{proof}

\begin{lemma}[Local bounded-$F$-length path replacement]\label{lem:local-replace}
Assume $M$ is compact and simply connected, and fix $L_0 < \infty$. Pairs $(\alpha, \beta)$ of paths in $H^1([0, 1], M)$ with common endpoints $\alpha(0) = \beta(0)$, $\alpha(1) = \beta(1)$ and $F$-Lipschitz constants at most $L_0$ admit a finite cover by relative $C^0$ neighborhoods in this pair space such that on each neighborhood there is a relative-endpoint homotopy from $\alpha$ to $\beta$, jointly continuous in the strong $H^1$ topology of $(\alpha, \beta)$ and the homotopy parameter, through paths of Finsler length at most a constant $K = K(M, F, L_0)$.
\end{lemma}

\begin{proof}
By~\eqref{eq:hessian-bounds}, every path with $F$-Lipschitz constant at most $L_0$ has $g$-Lipschitz constant at most $\mu_-^{-1/2} L_0$, so the space of such path pairs is compact in $C^0$ by Arzel\`a--Ascoli. Construct the local relative-endpoint homotopies using the auxiliary smooth Riemannian metric $g$ verbatim as in~\cite[Lemma~4.2, p.~17]{OAI345}: for each prototype pair $(\alpha_0, \beta_0)$ with endpoints $x_0, y_0$, choose a polygonal relative-endpoint homotopy using $g$-geodesics of length less than $r_g$, attach short $g$-geodesic endpoint connectors from $x$ to $x_0$ and $y_0$ to $y$ on fixed small time subintervals, and join the input paths $\alpha, \beta$ to the adjusted prototypes by pointwise short $g$-geodesic interpolation on a sufficiently small $C^0$ neighborhood. Every operation is strongly $H^1$-continuous, and every path in the homotopy has a uniform $g$-length bound $K_g$ on that neighborhood, hence a uniform Finsler length bound $\sqrt{\mu_+}\, K_g$ by~\eqref{eq:hessian-bounds}. Extracting a finite subcover yields $K = K(M, F, L_0)$.
\end{proof}

\begin{lemma}[Shortening one block with fixed endpoints]\label{lem:one-block}
Assume $M$ is compact and simply connected. There exist constants $C, D_0 > 0$, depending only on $(M, F, g)$, with the following property. For every path $\gamma \in H^1([0, 1], M)$ divided into finitely many pieces each of which, rescaled to $[0, 1]$, has $F$-Lipschitz constant at most $1$, there is an open neighborhood of $\gamma$ in this space of piecewise $F$-Lipschitz paths and a strongly $H^1$-continuous relative-endpoint homotopy on that neighborhood sending each input path $\eta$ in the neighborhood to a path of Finsler length at most $D_0$, such that every intermediate path along the homotopy starting at $\eta$ has Finsler length at most $\ell_F(\eta) + C$. The constants $C, D_0$ are independent of the number of pieces.
\end{lemma}

\begin{proof}
Set $D_0 := \diam_F(M) + 1$. For a prototype path, choose $F$-minimizing spokes from its initial point to all piece vertices, each of Finsler length at most $\diam_F(M)$. For nearby input paths, modify each spoke on fixed outer thirds of $[0, 1]$ by attaching short $g$-geodesic endpoint connectors so that on a sufficiently small neighborhood every spoke has Finsler length at most $D_0$ and $F$-Lipschitz constant at most $3 D_0$ (with the constant spoke at the initial vertex). Inductively replace the prefix ending at each vertex by its spoke, retiming the preceding spoke and the next piece onto halves of the enlarged prefix and applying Lemma~\ref{lem:local-replace} with $L_0 = 2 \max\{1, 3 D_0\}$ while leaving the untouched suffix unchanged in exact Finsler length, verbatim as in~\cite[Lemma~4.3, pp.~17--18]{OAI345}. Every active prefix has Finsler length at most $C := \max\{K(M, F, L_0), D_0 + 1\}$, while the untouched suffix retains its exact original Finsler length. Intersecting the finitely many neighborhoods for the given piece count yields the required local homotopy.
\end{proof}

\begin{lemma}[Star-coloring shortening by one]\label{lem:star-shorten}
Assume $M$ is compact and simply connected. For each integer $j \ge 0$, there exist $a_j, H_j > 0$ depending only on $(M, F, g, j)$ such that every $H^1$-continuous family $\Gamma : P \to \Omega^{<a}$ (respectively $\Gamma : P \to A_a$), where $P$ is a finite polyhedron of dimension at most $j$ and $a \ge a_j$, is homotopic through $\Omega^{<a+H_j}$ (respectively $A_{a+H_j}$) to a family in $\Omega^{<a-1}$ (respectively $A_{a-1}$).
\end{lemma}

\begin{proof}
Normalize the family to constant $F$-speed by Lemma~\ref{lem:arclength} (which fixes endpoints and preserves $\ell_F < a$). Choose $B > 0$ with $B/2 > D_0 + j C + 2$, and take
\[
a_j > \max\bigl\{(j + 1) B,\; 2(D_0 + (j + 1) C + 2)\bigr\}
\]
so that $k := \lfloor a/B \rfloor \ge j + 1$ for all $a \ge a_j$. Partition $[0, 1]$ into $k$ equal time blocks and each block into $\lceil a/k \rceil$ equal pieces; each piece, rescaled to $[0, 1]$, has $F$-Lipschitz constant at most $1$. Following~\cite[Lemma~4.4, pp.~18--19]{OAI345}, cover $P$ by finitely many common neighborhoods from Lemma~\ref{lem:one-block} for the first $j + 1$ blocks, pass to a barycentric subdivision whose closed stars are subordinate to this cover and colored by simplex dimension in $\{0, \dots, j\}$, and run the local recipe of a vertex $v$ of color $h$ on block $h + 1$ for fraction $s \min\{1, (j+1)\lambda_v\}$, where $\lambda_v$ denotes the barycentric coordinate of vertex $v$. Because all block recipes fix block endpoints, the homotopy preserves the basepoint $q = \gamma(0) = \gamma(1)$ throughout when $\Gamma$ maps into $\Omega$. At every $s \in [0, 1]$, at most $j + 1$ blocks are modified and each increases in Finsler length by at most $C$, so every intermediate path has Finsler length strictly less than $a + (j + 1) C =: a + H_j$. At $s = 1$, at least one block $h^*$ is completely shortened to Finsler length at most $D_0$ while the at most $j$ other active blocks each increase by at most $C$. If $\ell_F(\gamma) \ge a/2$, then the initial length of block $h^*$ is $\ell_F(\gamma)/k \ge a/(2k) \ge B/2$, so the final Finsler length is at most $\ell_F(\gamma) - B/2 + D_0 + j C < a - 2 < a - 1$; if $\ell_F(\gamma) < a/2$, then the final Finsler length is at most $a/2 + D_0 + j C < a - 1$ by the choice of $a_j$.
\end{proof}

\begin{lemma}[Filling at a fixed bounded level via the auxiliary Riemannian metric]\label{lem:fixed-filling}
Assume $M$ is compact and simply connected. For every $b > 0$ and every $j \ge 0$, there exists $R_{b, j} < \infty$ such that every finite singular $j$-cycle in $\Omega^{<b}$ (respectively $A_b$) that is null-homologous in $\Omega$ (respectively $\Lambda$) bounds a finite chain in $\Omega^{<R_{b,j}}$ (respectively $A_{R_{b,j}}$).
\end{lemma}

\begin{proof}
We treat $\Omega$; the proof for $\Lambda$ is identical. Normalize a cycle $z$ in $\Omega^{<b}$ by Lemma~\ref{lem:arclength} so that every loop in its support has $F$-speed strictly less than $b$, hence $g$-speed strictly less than $b_g := \mu_-^{-1/2} b$ by~\eqref{eq:hessian-bounds}. Choose an integer $N$ so large that $b_g / \sqrt{N} < r_g / 2$, where $r_g$ is the convexity radius of the auxiliary smooth Riemannian metric $g$, and consider the smooth Riemannian discrete energy
\[
E_{g, N}(x_1, \dots, x_{N-1}) := N \sum_{i=0}^{N-1} d_g(x_i, x_{i+1})^2, \qquad x_0 = x_N = q,
\]
on the open manifold of based $g$-polygons with consecutive $g$-distances less than $r_g$. Pick $b'_g \in (b_g, b_g + 1)$ so that $(b'_g)^2$ is a regular value of the smooth function $E_{g, N}$ and $b'_g / \sqrt{N} < r_g$. Then $Q_g := \{E_{g, N} \le (b'_g)^2\}$ is a compact smooth manifold with boundary, so $H_j(Q_g; \F_2)$ is finite dimensional. Applying the centered-interval $g$-geodesic replacement homotopy (the Riemannian special case of Lemma~\ref{lem:poly-approx}(1)) deforms the normalized cycle strongly in $H^1$ into the image of $Q_g$ without increasing $g$-energy (so every intermediate loop has $g$-energy at most $b_g^2$, hence Finsler length at most $\sqrt{\mu_+}\, b_g$), while every loop in the image of $Q_g$ has Finsler length at most $\sqrt{\mu_+}\, b'_g$. Choosing finite global fillings in $\Omega$ for a finite basis of $\ker(H_j(Q_g; \F_2) \to H_j(\Omega; \F_2))$ and taking $R_{b, j}$ strictly larger than the finite maxima of the Finsler lengths of all comparison chains, chosen basis fillings, and homotopies yields the desired bound.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:filling}]
Represent any finite $\F_2$-cycle as the image of a finite polyhedral cycle of dimension at most $j$ as in~\cite[Proposition~4.6, pp.~19--20]{OAI345}, apply Lemma~\ref{lem:star-shorten} repeatedly (re-normalizing by Lemma~\ref{lem:arclength} between steps) until the cycle drops below the fixed level $b_j := a_j + 1$, and fill at level $b_j$ by Lemma~\ref{lem:fixed-filling}. Because the peak length at step $r$ is at most $a - r + H_j$, taking $C_j > \max\{H_j, R_{b_j, j}\}$ yields the claimed uniform additive bound for all $a > 0$.
\end{proof}

\section*{Acknowledgments}

This work was done overwhelmingly by AI models, steered by the author, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result and claim in this paper and assumes full responsibility for its correctness.

\begingroup\raggedright

\endgroup

\end{document}